\documentclass[a4paper,11pt,reqno,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[a4paper,textwidth=153mm,textheight=233mm,top=30mm,
            headheight=14pt,headsep=15pt,footskip=24pt,centering]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{needspace}
\usepackage[unicode,bookmarksnumbered,bookmarksdepth=2,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Hypercube decompositions and Kazhdan-Lusztig polynomials in type A},
  pdfauthor={},
  pdfsubject={A proposed proof of the BBDVW hypercube recurrence},
  pdfkeywords={BBDVW, Bruhat intervals, symmetric group, Schubert varieties,
               hyperbolic localization, Kazhdan-Lusztig polynomials},
  pdfdisplaydoctitle=true}
\definecolor{ink}{gray}{0.06}
\definecolor{slate}{gray}{0.28}
\definecolor{teal}{gray}{0.12}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\IC}{\operatorname{IC}}

\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\rk}{\operatorname{rank}}

\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}
    \fontsize{16}{19.5}\selectfont\bfseries\@title\par
  \end{center}}
\renewcommand{\@setdate}{\textit{Preprint.}\enspace\@date\@addpunct.}
\makeatother
\title[Hypercube decompositions and Kazhdan--Lusztig polynomials]{%
Hypercube decompositions and\\
Kazhdan--Lusztig polynomials in type~$A$}
\date{December 2026}
\thanks{\emph{Provenance.} OpenAI Codex generated the proposed proof, exposition
and computational checks in response to a human research question.
The proof has not been independently verified.}

\begin{document}
\begin{abstract}
A hypercube decomposition of a Bruhat interval in a symmetric group
divides the edges at the minimum into internal and external edges.
We propose a proof that the BBDVW recurrence for Kazhdan--Lusztig
polynomials holds for every such decomposition. In tangent coordinates
on a transverse Schubert slice, we construct an action that fixes the
internal coordinates and scales the external ones simultaneously.
This action need not come from the diagonal torus of the flag variety.
We identify the Schubert cell containing each stratum of fixed support
in the external coordinate space, analyze the rank conditions under
dilation, and derive the recurrence by hyperbolic localization.
\end{abstract}
\maketitle

\vspace*{-1.1em}
{\small\tableofcontents}
\vspace*{-.9em}

\Needspace{8\baselineskip}
\section{Introduction and main theorem}\label{sec:intro}

The Kazhdan--Lusztig polynomial $P_{x,v}$ records the local intersection
cohomology of a Schubert variety at a point of the cell indexed by $x$
\cite{KL,KLgeom}. A hypercube decomposition of the interval $[x,v]$
suggests a way of computing this local invariant. It singles out a
smaller interval $[x,z]$ and organizes the edges leaving it into
Boolean cubes. One would like to recover $P_{x,v}$ from the
polynomials on the smaller interval and those at the tops of the cubes.

This is the recurrence of Blundell, Buesing, Davies, Veli\v{c}kovi\'c
and Williamson (BBDVW) \cite[Conjecture~3.8]{BBDVW}, arising from
the work of Davies et al.\ \cite{Nature}. Our main geometric assertion
is that the proposed separation of the edges can be realized by a
multiplicative group action on a transverse slice. The action is
especially simple after projection to tangent coordinates. Establishing
that it preserves the image of the slice occupies most of this paper.

\par\smallskip
\noindent\textbf{Related work.}
BBDVW proved the recurrence for a standard decomposition of an
arbitrary interval \cite[Theorem~3.7]{BBDVW}. Barkley and Gaetz
proved it for every decomposition of a lower interval $[e,v]$
\cite{BG}. Other uses of hypercube decompositions include the work
of Barkley and Gaetz on elementary intervals \cite{BGe} and of
Brenti and Marietti on formulas for $R$-polynomials \cite{BM}.
For a study of pairs of standard decompositions see \cite{Z}.
The question of combinatorial invariance asks whether the isomorphism
type of $[x,v]$ determines $P_{x,v}$. A recent preprint \cite{CI}
proposes a proof of invariance for arbitrary Coxeter systems.
Here the assertion concerns a specific formula for \emph{each}
decomposition in type~$A$. Our argument does not use invariance.

\par\smallskip
\noindent\textbf{Conventions.}
We follow the upward edge convention of \cite{BG}, reversing the
arrows in \cite{BBDVW}.
Let $x\le v$ in $S_n$, with $d(a,b)=\ell(b)-\ell(a)$ and $d=d(x,v)$.
In one-line notation $w_i=w(i)$, multiplication on the right by
$(i,j)$ swaps the entries in positions $i,j$. We use the ordinary
Bruhat order, with length given by inversion number. An edge $a\to b$ means that $b$ is obtained from $a$ by transposing
positions $i<j$ with $a_i<a_j$. We use all such edges, including those
of length difference greater than one. We write $P$ and $R$ for the
usual Kazhdan--Lusztig and $R$-polynomials, in the normalization
\[
 q^{d(a,v)}P_{a,v}(q^{-1})=\sum_{a\le b\le v} R_{a,b}(q) P_{b,v}(q).
\]

A hypercube decomposition is an interval $I=[x,z]\subseteq [x,v]$
satisfying the following two conditions.
\begin{enumerate}
\item If $I$ contains three of the four vertices of a directed
diamond in $[x,v]$, it contains the fourth. Here a diamond consists
of four distinct vertices with edges $a\to b,\ a\to c,\ b\to d,\
c\to d$. Since $I$ is an order ideal, only the case $a,b,c\in I$
needs testing.
\item At every $a\in I$, put $H_a=\{b\notin I:a\to b,\ b\le v\}$.
Each antichain $A\subseteq H_a$ in Bruhat order spans a unique
directed Boolean cube in $[a,v]$. Precisely, there is a unique
injection $\phi:2^A\to[a,v]$ with $\phi(\varnothing)=a$,
$\phi(\{b\})=b$ and $\phi(J)\to\phi(J\cup\{b\})$ for $b\in A\setminus J$.
Additional edges between image vertices are allowed.
\end{enumerate}
Write $\theta_a(Y)$ for the top of the cube on the maximal elements
of $Y\subseteq H_a$, with $\theta_a(\varnothing)=a$. We use
$H=H_x$, $\theta=\theta_x$, $C=\{b\in I:x\to b\}$, and $E=C\sqcup H$.
We call $H$ the external edges, $C$ the internal edges, $E$ all the
outgoing edges at $x$ in $[x,v]$ and $\theta$ the hypercube map.
Edges at a fixed vertex are identified with their other endpoints.
At any $a\in I$, the interval $[a,z]$ inherits both conditions in
$[a,v]$. In particular each rule below for the bottom $x$ also
applies at every such $a$.

\begin{theorem}[Hypercube recurrence]\label{thm:main}
For $x\le v$ in $S_n$ and every hypercube decomposition $I=[x,z]$ of
$[x,v]$, one has
\begin{equation}\label{eq:target}
 \sum_{Y\subseteq H}(q-1)^{|Y|}P_{\theta(Y),v}(q)
 = q^d \sum_{a\in I}R_{x,a}(q^{-1})P_{a,v}(q^{-1}).
\end{equation}
\end{theorem}

As in \cite{BG}, we allow $z=v$ in intermediate arguments, in which
case this identity follows from the defining relation for $R$.
For the original formulation with $z<v$, write
\[
 \partial P_{x,v}=\frac{q^d P_{x,v}(q^{-1})-P_{x,v}(q)}{q-1}.
\]
The equivalence with \cite[Conjecture 3.8]{BBDVW} can be seen directly.
With coefficients $\gamma_a$ defined by the triangular system
\[
  P_{b,v}=\sum_{b\le a\le z}\gamma_a P_{b,a}
               \qquad (x<b\le z),
\]
the inductive piece of BBDVW is $\sum_{x<a\le z}\gamma_a\partial P_{x,a}$.
By the $R$-polynomial relation this gives
\[
 (q-1)\sum_{x<a\le z}\gamma_a\partial P_{x,a}
 =\sum_{x<b\le z}R_{x,b}\sum_{b\le a\le z}\gamma_a P_{b,a}
 =\sum_{x<b\le z}R_{x,b}P_{b,v}.
\]
This is the simplification of \cite[\S3.1]{BG}. The hypercube piece
multiplied by $q-1$ is
\[
 -q^d\sum_{\varnothing\ne Y\subseteq H}
             (q^{-1}-1)^{|Y|}P_{\theta(Y),v}(q^{-1}).
\]
Replacing $q$ by $q^{-1}$ in \eqref{eq:target} and multiplying by
$q^d$ therefore gives precisely $\partial P_{x,v}$ equal to the
sum of the two pieces, after division by $q-1$. The usual degree
bound $\deg P_{x,v}<d/2$ for $x<v$ makes this a recurrence for $P$.

\Needspace{5\baselineskip}
\subsection{Outline of the proof}

\begin{enumerate}
\item In Sections~\ref{sec:slice}--\ref{sec:action} we identify two
parts of a Schubert slice and show that a dilation of the slice
would imply \eqref{eq:target}. The issue is to scale a prescribed
set of coordinates even when no cocharacter of the original
diagonal torus gives the desired signs.
\item Section~\ref{sec:lift} removes simple descents. In
Sections~\ref{sec:grade}--\ref{sec:schur} a path degree argument
makes all the rank equations at cuts with no slack compatible
with dilation. These equations include the ones that reconstruct
the omitted coordinates.
\item Sections~\ref{sec:square}--\ref{sec:middle} study a minimal
failure at a generic point. Deleting a source or a sink constrains
the map from kernel to cokernel of each rectangular submatrix.
Nonvanishing propagates through a whole block of the top
permutation. This leaves two specific forms of rank constraint.
\item Sections~\ref{sec:frozen}--\ref{sec:bands} treat these forms.
We complete certain partial permutations to control the degrees
of paths across a cut. For a square of corank one we compare degrees
with different endpoints and use the inverse flag to handle missing
paths. Section~\ref{sec:conclusion} concludes the proof.
\end{enumerate}

Appendix~\ref{sec:finite} checks the dilation through $S_8$
independently of the general argument after the descent reduction.
Appendix~\ref{sec:directcheck} evaluates the polynomial identity
directly through $S_6$. Neither computation enters the proof.

\Needspace{5\baselineskip}
\subsection{The flag chart and its coordinates}

Let $G=\mathrm{GL}_n$ with upper and lower triangular Borel
subgroups $B_+$ and $B_-$. In the flag variety $G/B_+$ consider the slice
\[
 S_{x,v}=(B_-xB_+/B_+)\cap\overline{B_+vB_+/B_+}.
\]
We identify a permutation with its permutation matrix.
A flag in the opposite cell at $x$ has a unique
matrix representative $M$ with the first $p$ columns spanning its
$p$-space, and
\[
 M_{x_i,i}=1,\qquad M_{x_j,i}=X_{ij}\quad(i<j,\ x_i<x_j),
\]
with the remaining entries zero. These are the usual echelon
coordinates. Write
\[
 r_w(p,b)=\#\{i\le p:w_i>b\},\qquad
 r_M(p,b)=\rk M_{\{b+1,\ldots,n\},\{1,\ldots,p\}}.
\]
The Schubert conditions are $r_M(p,b)\le r_v(p,b)$ for every $p,b$,
and the cell of $w$ is given by equality with all $r_w(p,b)$.
The Bruhat order is entrywise order on these rank matrices.

In terms of pairs of positions the three sets of coordinates are
\[
\begin{aligned}
 E&=\{(i,j):i<j,\ x_i<x_j,\ x(i\,j)\le v\},\\
 C&=\{(i,j)\in E:x(i\,j)\le z\},\qquad H=E\setminus C .
\end{aligned}
\]
The projection we will use throughout is
\[
 \iota\colon S_{x,v}\longrightarrow\A^C\times\A^H,\qquad
 MB_+\longmapsto (X_C,X_H)
 =\bigl((M_{x_j,i})_{(i,j)\in C},(M_{x_j,i})_{(i,j)\in H}\bigr).
\]

\begin{lemma}\label{lem:embed}
Projection to the entries indexed by $E$ is a closed embedding
$S_{x,v}\hookrightarrow\A^E$. Each omitted entry $X_{ij}$ is a
polynomial in the retained ones. Its monomials are products along
paths $i=i_0\to i_1\to\cdots\to i_m=j$ increasing in both positions
and $x$-values. In this embedding $T_x S_{x,v}=\A^E$.
\end{lemma}
\begin{proof}
A swap $(i,j)$ adds one to $r_x$ precisely on
$[i,j)\times[x_i,x_j)$. Thus it gives an edge in $E$ if and
only if $r_v-r_x$ is positive throughout that rectangle.
For an omitted entry choose a cut $(p,b)$
in that rectangle with $r_x(p,b)=r_v(p,b)$. Put
$K=\{k\le p:x_k>b\}$ and use dot indices $N_{ji}=M_{x_j,i}$.
The matrix $N_{K,K}$ is unit lower triangular of size $r_x(p,b)$.
The rank condition gives
\[
 X_{ij}= N_{j,K} (N_{K,K})^{-1} N_{K,i}.
\]
Expansion of the inverse gives sums of products along paths with
at least two steps. Thus induction on $j-i$ gives the polynomial
description. The full set of rank equations after substitution cuts
out the projected image. Each coordinate axis of $\A^E$ lies in
the image by the rank criterion for a single swap, proving the
tangent-space assertion.
\end{proof}

The diagonal torus $T$ multiplies $X_{ij}$ by $t_{x_j}/t_{x_i}$.
The cocharacter $t_k=s^k$ contracts the slice to its origin. We
identify $S_{x,v}$ with its embedded image. Write
$V_C=\{X_h=0:h\in H\}$ and $V_H=\{X_c=0:c\in C\}$.
This is the choice of embedding in \cite[Remark 6.3(2)]{BBDVW}.

For $s\in\Gm$, first put $\delta_s(X_C,X_H)=(X_C,sX_H)$ in the
ambient space. Let $M(s)$ denote the matrix reconstructed from
$\delta_s X$ by the polynomials of Lemma~\ref{lem:embed}. More
explicitly, writing $N(s)_{ji}=M(s)_{x_j,i}$, we have
\[
 N(s)_{ji}=
 \begin{cases}
 s^{\mathbf 1_H(i,j)}X_{ij}, &(i,j)\in E,\\
 N(s)_{j,K}N(s)_{K,K}^{-1}N(s)_{K,i},
     &i<j,\ x_i<x_j,\ (i,j)\notin E .
 \end{cases}
\]
Here each omitted pair uses one fixed equality cut in its rectangle
and the associated set $K$ from the proof. The pivots and prescribed
zeros stay fixed. The issue is whether $r_{M(s)}\le r_v$ for every
$s$. Theorem~\ref{thm:dilation} answers this question.

\medskip
\noindent\textbf{A singular example.}
Consider $x=1324$, $z=3142$ and $v=3412$. We check the decomposition
in Example~\ref{ex:split}. Write
\[
 a=X_{12},\qquad b=X_{13},\qquad c=X_{24},\qquad d'=X_{34}.
\]
The pairs $(a,d')$ and $(b,c)$ are internal and external, respectively.
At cuts $(1,3)$ and $(3,1)$ the rank conditions give
\[
 M=\begin{pmatrix}
 1&0&0&0\\
 b&0&1&0\\
 a&1&0&0\\
 X_{14}&c&d'&1
 \end{pmatrix},
 \qquad
 X_{14}=0,\qquad X_{14}=ac+bd'.
\]
All other bounds are automatic. Thus the slice is the quadric
$ac+bd'=0$. Scaling $(b,c)$ multiplies its equation by the same
factor. Both coordinate planes lie in the quadric.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,
                    every node/.style={inner sep=1.8pt},
                    edge/.style={->,line width=.55pt}]
 \foreach \a/\t in {0/3142,6/2413}{
   \node (top\a) at (\a,1.65) {$\t$};
   \node (bot\a) at (\a,0) {$1324$};
 }
 \node (cl) at (-1.52,.825) {$3124$};
 \node (cr) at (1.52,.825) {$1342$};
 \node (hl) at (4.48,.825) {$2314$};
 \node (hr) at (7.52,.825) {$1423$};
 \foreach \name in {cl,cr}{
   \draw[edge] (bot0)--(\name);
   \draw[edge] (\name)--(top0);
 }
 \foreach \name in {hl,hr}{
   \draw[edge,densely dashed] (bot6)--(\name);
   \draw[edge,densely dashed] (\name)--(top6);
 }
 \node[below left=0pt] at (-.79,.42) {$a$};
 \node[below right=0pt] at (.79,.42) {$d'$};
 \node[below left=0pt] at (5.21,.42) {$b$};
 \node[below right=0pt] at (6.79,.42) {$c$};
\end{tikzpicture}
\caption{The ideal $[1324,3142]$ (left) and the external cube
(right). The labels at $1324$ are the four edge coordinates.}
\label{fig:two-squares}
\end{figure}

The external square has top $2413$ (Figure~\ref{fig:two-squares}).
Since $P_{w,v}=1$ for $x<w\le v$ and $R_{x,z}=(q-1)^2$, writing
$P_{x,v}=1+\lambda q$ gives the two sides of~\eqref{eq:target} as
\[
 (1+\lambda q)+2(q-1)+(q-1)^2=q^2+\lambda q,\qquad
 q^3\bigl(q^{-2}+\lambda q^{-1}\bigr)=q+\lambda q^2,
\]
respectively. Equating them gives $\lambda=1$.

\Needspace{8\baselineskip}
\section{The slice in the external directions}\label{sec:slice}

We prove the support statement needed from \cite[Conjecture 6.2]{BBDVW}.
The argument below is by direct comparisons of transpositions.

\begin{theorem}\label{thm:external}
In the coordinates on $S_{x,v}$ indexed by outgoing edges, its
intersection with $\{X_c=0:c\in C\}$ is the whole affine coordinate space
on $H$. For each $Y\subseteq H$, points of that space of support $Y$
belong to the Schubert cell of $\theta(Y)$.
\end{theorem}

The support is the set of nonzero edge coordinates. The intersection
of the external space with a Schubert cell is the \emph{union} of
the support strata with that label. Thus the statement here is a
containment for each support. Different supports can have the same
label. For example, take
$x=123$, $z=132$, $v=321$. At $x$ the two external endpoints
$213,321$ are comparable, and at $132$ the two external endpoints
$231,312$ have just the one common upper neighbor $321$. This is a
hypercube decomposition, and both $\{321\}$ and $\{213,321\}$ map
to $321$.

\Needspace{5\baselineskip}
\subsection{Local rules}

We identify an outgoing transposition $a=(i,j)$ with its endpoint $xa$
when speaking of the order on edges. Write $i\to j$ for the ordered
pair of positions, so $i<j$ and $x_i<x_j$. Its rectangle is
$[i,j)\times[x_i,x_j)$. Comparability of two outgoing edges means
containment of their rectangles, by the rank criterion. Calculations
with a subset of positions use their relative order and the relative
order of their values. The rank differences extend to the original
matrix by repeating rows and columns, and by padding with zeroes.
This also works for simultaneous pointwise comparisons with a maximum
of several rank matrices, all based at the same permutation. In
particular, if a rank matrix is bounded above by that maximum and all the
given permutations are at most $v$, the new one is at most $v$.

We use three elementary observations.
\begin{enumerate}
\item On $i<j<k$ with $x_i<x_j<x_k$, if $(i,k)$ is an edge in the
interval, so are $(i,j),(j,k)$. Giving internal edges weight zero and
external ones weight one, the weight of the long edge is the sum of the
other two. Indeed, an internal long edge has both short edges internal.
If both short edges are internal, diamond closure gives both
three-cycles and then the long edge. If both are external, the two
three-cycles contradict uniqueness of their square.
\item Two nested external edges have an endpoint position in common.
Otherwise, on four positions of relative type $1234$, the inner edge
is $(2,3)$ and the outer one $(1,4)$. By the first observation,
$(1,2),(3,4)$ are internal. Their common successor $2143$ belongs to
the ideal by diamond closure. Its four cross pairs are external since
their upper endpoints dominate $1324$, and all four are at most $4231$.
They are incomparable. Their cube would be inside the four positions.
Indeed, the two-step completions of a pair of distinct transpositions
use only those positions, by the factorizations of a product of two
transpositions. Applying this on successive squares proves the claim.
A four-cube based at $2143$ must end at $4321$ in relative length six,
which has only three lower covers.
\item For an internal $(j,k)$, at most one external edge containing it
properly can share a position with it. For two such edges with a
common head $k$, their tails must be incomparable as dots. Otherwise,
writing the tails as $a<b$ with $x_a<x_b$, the external edge $(b,j)$
given by the first observation is properly inside the external
$(a,k)$, contrary to the second. Thus the four dots have type
$2134$. After the swap $(j,k)$ we have type $2143$ with all four cross
edges external and available. In fact their endpoints dominate
$3124$ or $2314$ and lie below $4132$ or $2431$, the two original
long endpoints.
The previous contradiction applies. The common-tail case is dual.
In the remaining case the relative pattern is $1234$ with external
$(1,3),(2,4)$ and internal $(2,3)$. After $(2,3)$ the four edges
$(1,2),(1,3),(2,4),(3,4)$ are external, available and incomparable.
A four-cube from $1324$ must end at relative length at least five.
The possibilities $3421,4312$ have only three lower covers, and
$4231,4321$ would give the long edge $(1,4)$ at $1234$.
The latter is impossible by the first observation since
$(1,2),(2,4)$ are external.
\end{enumerate}
All assertions hold at every member of the ideal. To reverse both
positions and values use $w\mapsto w_0ww_0$, where $w_0$ is the
decreasing permutation. This preserves Bruhat order, edge colors
and the two axioms, with positions and values relabeled throughout.

\Needspace{5\baselineskip}
\subsection{Ordering the transpositions of an antichain}

For an antichain $A$ of external edges, give intersecting pairs $a,b$
the order in which they multiply on the right of $x$ to give the top of
their square. Disjoint pairs commute. From the three-position calculation,
edges with a common tail occur in decreasing order of head positions,
and edges with a common head in increasing order of tail positions.
For $i\to j\to k$, either order is possible, and exactly one of the
two products is at most $v$. In the order $(i,j),(j,k)$ the rank
increment is one on the two edge rectangles and on
$[j,k)\times [x_i,x_j)$, and zero elsewhere. In the reverse order
the additional rectangle is $[i,j)\times [x_j,x_k)$.

\begin{lemma}\label{lem:word}
These pair orders have a common linear extension. For any such extension,
multiplying the ordered transpositions of any subset on the right of
$x$ gives its cube vertex.
\end{lemma}
\begin{proof}
At any one position all the pair orders are transitive. For example, two
incoming edges with tails $a<b$ have $x_a>x_b$ and occur in that order.
If the second precedes an outgoing edge, the extra rectangle for the
first to precede it is smaller, so the first precedes it as well.
The case of two outgoing edges follows by the same rectangle comparison
or by duality. A triangle of three distinct dots joined by three edges is
impossible by incomparability.

Proceed by induction on $|A|$, the assertion for sizes up to two being
immediate. A shortest directed cycle of pair orders has no chord,
and cannot be in a star. Hence its edges are the successive sides
$(a_1,a_2),(a_2,a_3),\ldots,(a_m,a_1)$ of a simple cycle of dots,
in that cyclic order. By induction the cycle would use all of $A$.
Omitting any one side and multiplying the others in order always gives
the same cycle $(a_1\,a_2\,\cdots\,a_m)$. This contradicts distinctness
of the facets.

The ordered product for $A$ is an undirected transposition neighbor of
all the known facets, since a single deletion changes a product by a
conjugate transposition. Two distinct permutations have at most three
common such neighbors. Three can occur only when their quotient is a
three-cycle, and then the three incident transpositions lie on three
dots. Indeed the quotient is a product of two distinct transpositions.
A product of two disjoint transpositions has two ordered factorizations
and a three-cycle has three. Thus if the ordered product differed from
the cube top, these two permutations would have $|A|$ common neighbors,
which already rules out $|A|\ge4$. For $|A|=3$ the labels
obtained by deletion are the three original transpositions conjugated
by their respective suffixes. They generate the same group as the
original three, by backwards substitution. Three edges of a forest
generate a group moving at least four dots, which rules out the
exceptional case. Existence of the cube now proves the assertion.
\end{proof}

Regard a word as a sequence of swaps on numbered wires. At each swap
the values on the two wires trade places. A marker for an extra swap
means the two slots where that swap would take place, with the swap
omitted. Slots are specified by their order on the individual wires.
When $D$ is an antichain and $a$ is incomparable with every member
of $D$, put $w=\theta(D)$. The edge from $w$ to $\theta(D\cup\{a\})$
exchanges the two output positions reached by following the two marked
slots through the rest of the swaps of $D$. The values in these
positions are the inputs arriving at the slots. This is just
conjugation by the suffix of a word. Denote this transposition at $w$
by $a_D$. The description is independent of commuting disjoint swaps.

The tail and head of a marker lead to outputs in increasing positional
and value order. Start with no other swaps and insert the others one
at a time in their prescribed places. Inserting one changes either the
arriving values (when earlier than the marker) or the output positions
(when later), never both. At each stage the marker defines an upward
edge by Lemma~\ref{lem:word}, so the two orders must agree. Hence
neither can reverse.

\Needspace{5\baselineskip}
\subsection{Transport of a nested pair}\label{sec:transport}

Let $e=(i,j), f=(i,k)$ be external with $i<j<k$ and
$x_i<x_j<x_k$. Write $t=(j,k)$ and $y=xt$, which is internal by
the first observation. Let $D$ be an antichain of external edges
incomparable with both $e$ and $f$. On wire $i$ the markers of $e,f$
have the same slot relative to $D$. For edges with tail $i$ this follows
from incomparability with both. For incoming edges this follows because
each possible extra rectangle for the longer edge contains the
corresponding one for the shorter edge.

Mark wire $j$ at $e$ and wire $k$ at $f$. For $g\in D$ touching $j$
or $k$ before its marker, exchange the name of that position with the
other one in $g$. Otherwise leave $g$ alone. Denote the result by
$\widehat g$. In other words, exchange the initial portions of wires
$j,k$ up to the two marks.

\begin{lemma}[Local calculation]\label{lem:local}
At $y$ the edges $\widehat D=\{\widehat g:g\in D\}$ together with
$E_1=(i,j), E_2=(i,k)$ form an external antichain of size $|D|+2$.
The local word orders on these wires are precisely those obtained by
exchanging the initial portions as above, putting $E_2$ then $E_1$
at the marks, with both at the common slot on wire $i$.
\end{lemma}

\begin{proof}
Call a label touching a marked wire \emph{early} if its slot
precedes the mark on that wire, and \emph{late} otherwise. At
$i$ use the common slot. A label of $D$ meets at most one of
$i,j,k$, since $e,f$ are excluded and $t$ is internal. Write
$A=x_i<B=x_j<C=x_k$.

We can use inversion throughout this calculation. A label $g$ at
$x$ becomes $xgx^{-1}$ at $x^{-1}$, and word orders reverse since
$(xg_1\cdots g_m)^{-1}=x^{-1}(xg_mx^{-1})\cdots(xg_1x^{-1})$.
In particular early and late are interchanged. The exchange rule
is compatible with inversion. Indeed $y=xt$, and when $g$ is
early we have $y\widehat g y^{-1}=xgx^{-1}$, whereas for late
$g$ the image is conjugated by $xtx^{-1}$ relative to its old
name. The labels $E_1,E_2$ at $y$ are interchanged relative to
the names of $e,f$.

\emph{Single labels.}
On the three positions, $yE_1,yE_2$ lie above $xe$ and below $xf$.
They give two incomparable external edges, ordered $E_2,E_1$.
For $g$ disjoint from all three positions, $y g=xgt$ lies above
$xg$ and below $xgf$, so is external and incomparable with the
two new edges by the second local observation.

For an early label $g$ let $r$ be its other position. The possibilities
are contained in the following table. The entries in a column
refer respectively to the position and value at $r$.
\[
\begin{array}{c|cc}
 &g=(r,d)&g=(d,r)\\ \hline
 d=i & r<i,\ x_r<A & r>k,\ A<x_r<B\\
 d=j & r<i,\ A<x_r<B & r>k,\ B<x_r<C\\
 d=k & r<i,\ B<x_r<C & r>k,\ C<x_r
\end{array}
\]
Here are the details. At $i$ use incomparability with $e,f$
and the common-tail order. For an edge into $j$ or $k$ use
the common-head order and incomparability with the corresponding
mark. In the case of an edge into $k$ we also use the third local
observation, which excludes an additional external edge containing
$t$ and sharing its head. For an edge out of $j$ the same observation
excludes one containing $t$ with the same tail, and incomparability
with $f$ excludes a rectangle inside it. If $j<r<k$ and $x_r>C$,
the extra rectangle for $e$ to precede $g$ lies inside that of $f$,
so $g$ is late. This gives the table.

Thus $r$ is outside $[i,k]$ and $xg$ is increasing on $i,j,k$.
The word $gf$ is available at $x$, by the order or disjointness.
Consequently $y\widehat g=xgt$ lies above $xg$ and below $xgf$.
Also $y\widehat g E_\nu=xgt E_\nu\le xgf$ for $\nu=1,2$.
This last product is reached by upward steps from both singletons.
From $yE_\nu$ one uses the conjugate of $g$ by the suffix
$t E_\nu$, which preserves the positional order of its two ends
since $r$ is outside. From $y\widehat g$ use the increasing
triple at $xg$. For incident pairs incomparability follows from
the table, and for disjoint pairs it follows from the second
observation. Thus $\widehat g$ precedes each mark it meets.
Inversion gives the assertions for late labels.

\emph{Pairs with a shared wire before and after exchange.}
If neither label uses $j,k$, the pair is unchanged. Any upward
completion at $y$ then gives one at $x$ by undoing the disjoint
$t$, so the order is also unchanged. If both use the same marked
wire $j$ or $k$ and both are early, its position is renamed and
the two other ends are outside $[i,k]$. Hence incomparability
and the order in the common-head and common-tail cases persist.
For a composable pair, let $w$ be the ordered product of its
two labels at $x$, without the initial $x$. The product in
the same order at $y$ is $xwt$. Both $xwe$ and $xwf$ are
available and above $xw$, by the cube words. In particular
$(xw)_i<(xw)_j,(xw)_k$. If $(xw)_j>(xw)_k$ then $xwt<xw$.
Otherwise $xwt\le xwf$. Thus the proposed product is available,
which forces its order. The case of two late labels follows by
inversion.

Next suppose $g$ touches $j$ or $k$ and the other label $h$
touches neither, but shares $r$ with $g$. Take $g$ early by
inversion. The other end $u$ of $h$ is distinct from $i$ by
the table and incomparability with $e$. For a composable pair
the same argument with $xwt$ applies, since $h$ is disjoint
from $i,j,k$ and can be placed before either mark. For labels
having a common head or tail only $j<u<k$ could change the
relative order of the other ends. We exclude this case.

If $g$ uses $k$, incomparability forces $x_u>C$.
For $g=(r,k)$ we have $h=(r,u)$ and the order $g,h,f$ is
permitted for the three labels (the last two commute). Inserting
$g$ before $h,f$ sends its ends $r,k$ to $u,i$, reversing
their order. For $g=(k,r)$ we have $h=(u,r)$ and order $h,g,f$.
Inserting $h$ before $g,f$ sends its ends $u,r$ to $u,i$,
again impossible by the marker orientation.

If $g$ uses $j$, incomparability forces $x_u<B$. We have
$x_u>A$ as well. This is immediate for $g=(r,j)$ since
$x_u>x_r>A$. For $g=(j,r)$ the contrary inequality $x_u<A$
would allow $e$ before $g$. Indeed its extra rectangle
$[j,r)\times[A,B)$ is covered by the rectangles of $f$ and
$h=(u,r)$. This contradicts uniqueness since $g$ is early.
At $y$ the two labels $\widehat g,h$ are now nested with
remaining side $(u,k)$ internal. Their larger member and $E_2$
are distinct external edges containing that internal side and
sharing a position with it, contradicting the third observation.

\emph{New shared wires.}
Two labels at different marked wires $j,k$ cannot share their
other end if one is early. That end is outside $[i,k]$ and
the two original labels would be nested. Thus the changed labels
are distinct. For newly incident pairs it suffices by inversion
to consider $g$ early at $j$, $h$ late at $k$. From the table
and its inverse the choices are
\[
\begin{array}{c|cc}
 &\text{incoming}&\text{outgoing}\\ \hline
 g &(r,j),\ r<i,\ A<x_r<B &(j,r),\ r>k,\ B<x_r<C\\
 h &(u,k),\ j<u<k,\ x_u<A &(k,u),\ u>k,\ x_u>C .
\end{array}
\]
If both are incoming, the new pair at $k$ is incomparable
and $\widehat g$ precedes $h$ by the common-head order.
If both are outgoing, necessarily $r>u$. Otherwise the extra
rectangle $[j,r)\times[A,B)$ for $e$ to precede $g$ is
covered by the rank increment of $xfh$ over $x$, contradicting
the early order. Thus they are again incomparable in the
required order.

If $g$ is incoming and $h$ outgoing, the extra rectangle for
$\widehat g$ before $h$ is $[k,u)\times[x_r,B)$, covered by
the increment of $xfh$ and disjoint from the increment of $y$.
If $g$ is outgoing and $h$ incoming, the extra rectangle is
$[u,k)\times[B,x_r)$. The increment of $y$ is one there, but
that of $xgh$ is two, since the two original disjoint swaps
both contribute. Thus in both cases the required product is
available, and the order follows by uniqueness. Every remaining
pair is disjoint after the exchange, and hence incomparable
by the second observation. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:nest}
The transported edges $e_D,f_D$ are nested in the same order with common
tail. The corresponding assertion holds for common heads.
\end{lemma}
\begin{proof}
In the diagram of $D$, let the output positions of the three marks
be $P,J,K$ and the values there be $a,b,c$, respectively. The initial
exchange of wires in Lemma~\ref{lem:local} is accompanied by the swap
of initial values in $y$. Thus at the two cuts we reconnect the input
at $j$ to the output at $k$ and conversely. The two cut trajectories
are distinct. If a trajectory joined the two cuts, the reconnection
would close a directed loop, impossible in the ordered diagram of
$\widehat D$. The common trajectory at $i$ is distinct from both by
the individual marker descriptions.

Consequently at $\theta_y(\widehat D)$ the values in positions $P,J,K$
are $a,c,b$. The two extra swaps transported there are $(P,K)$ then
$(P,J)$, in this order for their product. Indeed, no intervening event
uses the common slot, and their output paths are distinct, so this
also follows by following the three trajectories with both swaps
inserted. We know $P<J,K$ and $a<b,c$ by the marker orientation.
The double insertion has values $c,b,a$ in positions $P,J,K$ and
is reached from the single insertion of $(P,J)$, whose values there
are $c,a,b$. Upwardness therefore forces $J<K$. From the other
single insertion, with values $b,c,a$, it forces $b<c$.
Undoing the exchange gives
the required nesting at $\theta(D)$. The common-head case follows
by reversing positions and values, which preserves the right
multiplication orders of the relabeled transpositions.
\end{proof}

\Needspace{5\baselineskip}
\subsection{The maximum in each exterior power}

Fix a value cut $q$. Call a value high if it is strictly greater
than $q$, and low otherwise.
Write $F_q(w)=\{s:w_s>q\}$. Order these equal-size sets by
$F\preceq F'$ if every initial segment contains at least as many
members of $F'$ as of $F$. A swap is active when it exchanges a low
value on the left with a high value on the right. In an antichain
word every swap is increasing, so all other swaps preserve the
high set. Deleting the latter gives an all-active word with the
same final high set. Along an all-active word, low values move to
larger positions and high values to smaller positions. Each such move
also goes in the same direction in the \emph{original} dot values,
since every label is an increasing pair at $x$.

We record the only extra comparison needed when both endpoints of
a larger edge are used. Suppose an all-active antichain consists
of $D$ together with
\[
 e=(i,j), \qquad h=(l,k), \qquad
 e,h<f=(i,k)\in H,
\]
where every member of $D$ is incomparable with $f$.
The two interior dots $j,l$ are incomparable in the dot order.
Indeed $j=l$ is excluded by the triangle rule. If $j<l$ and
$x_j<x_l$, then $(i,l)$ and $(l,k)$ would both be external
below $f$. If $l<j$ and $x_l<x_j$, the first observation gives an
external $(l,j)$ strictly inside $f$.

Set $w=\theta(D)$. By Lemma~\ref{lem:nest} the three transported
transpositions at $w$ are
\[
 e_D=(P,J),\qquad h_D=(L,K),\qquad f_D=(P,K).
\]
The two slots at $i,k$ agree with the corresponding ones for $f$
as in the preceding argument. There is no trajectory in $D$ joining
the marks at $j,l$. Such a segment between them would carry one value
in the all-active word with $e,h$ inserted, so its positions and
original dot values would be monotone in the same direction, contrary
to incomparability. Thus the two transported swaps are disjoint.
In particular the effect of inserting both is their product at $w$,
and both are active there.

\begin{lemma}\label{lem:two}
In this situation $J<L$ if $j<l$, and $w_J<w_L$ if $j>l$.
\end{lemma}
\begin{proof}
Use the same exchange at $j,k$ as in Lemma~\ref{lem:local}. At $y$
there is an extra external edge
\[
 u=\begin{cases}
 (l,k)<E_2&\text{if }j<l,\\
 (l,j)<E_1&\text{if }l<j .
 \end{cases}
\]
This follows by the four-position calculation $xh\to yu\le xf$.
It is incomparable with the other $E$ in each case.

Here is the extra order information at $u$. If $\widehat g$ is
comparable with $u$ for $g\in D$, then $u<\widehat g$ and $g$
touches exactly one of $j,l$. It precedes the respective marker
$e$ or $h$ if $j<l$, and follows it if $l<j$. For the other $g$
touching $l$, the order of $\widehat g$ relative to $u$ is that
of $g$ relative to $h$ on this wire.

To prove these assertions take $j<l$, so $A<x_l<B$ in the
notation $A=x_i,\ B=x_j$ of the local calculation. Now
$u=(l,k)<E_2$. A comparable $\widehat g$ must be larger than
$u$ since it is incomparable with $E_2$. By the second local
observation it shares an end with $u$. If it has head $k$,
it cannot have kept that head from $x$ since it would already
have contained $h$. It is therefore an early label at $j$.
If it has tail $l$, its other end is after $k$, so it is
unchanged by the exchange and precedes $h$ by the common-tail
order. Here no label can join $j$ and $l$, since they are
incomparable dots.

For a label meeting $l$ and remaining incomparable with $u$,
the common-tail order is unchanged. For an incoming label
$(r,l)$, the extra rectangle for its order with $u$ is contained
in the corresponding one for its old order with $h$. In fact
these extra rectangles at $y$ are $[l,k)\times[x_r,x_l)$
or $[r,l)\times[x_l,B)$ according to the order. Both are
disjoint from the increment of $y$ over $x$, so the old order
is still available. Uniqueness forces it. Inversion, which
reverses the orders and takes $u$ to the corresponding label
for the inverted triple, proves the case $l<j$.

Delete from $D$ the edges in the comparable cases, obtaining $D_0$.
When $j<l$ the output positions $J,L$ of the two marks do not
change. Indeed the deleted swaps are earlier on their respective
wires. The trajectory leaving a mark cannot visit an earlier event
on that wire, and it cannot use a deleted event at the other wire
either. Such a visit would reach the other dot along a monotone
trajectory of the all-active word. Here one follows the path up to
the first encounter with a deleted event. If the path were to meet
the other marker first, the same monotonicity would already rule this
out. When $l<j$, the identical argument tracing backwards preserves the
arriving values $w_J,w_L$.

Now $u$ is incomparable with $\widehat D_0$.
Its slot at $l$ has the order just verified. The other slot agrees
with that of its containing edge. The trajectory at $l$ in the
$D_0$ diagram is distinct from the one at $j$ by the preserved
positions or values, and from the one at $k$ by the marker for $h$.
It is distinct from the one at $i$ by the nested transport of $h<f$.
Thus the exchange leaves that trajectory unchanged.
Write $P_0,J_0,L_0,K_0$ for the output positions using $D_0$ and
$a_0,b_0,d_0,c_0$ for the four values in these positions before exchange.
After exchange the values are $a_0,c_0,d_0,b_0$.
The edges $E_1,E_2$ act at $(P_0,J_0),(P_0,K_0)$ with $E_2$ first.

If $j<l$, transport $u<E_2$ through $\widehat D_0$ and $E_1$.
At the new bottom $u$ still acts at $(L_0,K_0)$, whereas $E_2$
acts at $(J_0,K_0)$ by conjugation. Lemma~\ref{lem:nest} gives
$J=J_0<L_0=L$. If $l<j$, transport $u<E_1$ through $\widehat D_0$
and $E_2$. The source of the containing edge now has value $b_0$
and that of the smaller one has value $d_0$. Hence $w_J=b_0<d_0=w_L$.
\end{proof}

\begin{lemma}\label{lem:maximum}
For $Y\subseteq H$, set $A=\max Y$. Among all all-active antichain
subwords from $Y$, the greatest final high set is $F_q(\theta(A))$.
Exactly one all-active subword, regarded as a set of labels, attains it.
\end{lemma}
\begin{proof}
For subsets of $A$ the upper bound follows from inclusion of cube
vertices in Bruhat order. For equality, compare binary states backwards
through the ordered word for $A$. At an active step of this word,
skipping the swap and achieving the same final state at that step
would require a strictly greater high set just before the step.
This is impossible by applying the cube bound to that prefix.
At an inactive step the two final bits coincide and the two earlier
bits must coincide as well. Thus the only all-active choice is the set
of active steps of $A$.

For an all-active antichain $B$ using an edge outside $A$, choose
$f\in A$ above such an edge. Write $D$ for the part of $B$ incomparable
with $f$. The other edges are all properly inside $f$ and share one
endpoint with it. At most one uses each endpoint. Indeed between two
swaps with the same tail there would need to be an incoming swap on
that wire for both to be active, but every such incoming edge is
ordered on the same side of both, by the rectangle test with $f$.
The common-head assertion is dual.

At $w=\theta(D)$, replacing a single such edge by $f$ strictly
increases the high set by Lemma~\ref{lem:nest}, since the smaller
swap is active and shares either the low source or the high target.
If there are two, use the notation above. Both are active at $w$,
so $w_J>q\ge w_L$. Lemma~\ref{lem:two} forces $J<L$. The two swaps
increase the prefix counts by one on the disjoint intervals
$[P,J),[L,K)$, while $f_D$ increases them on all of $[P,K)$.
Again this is a strict increase. After replacing the smaller edges
by $f$, delete inactive steps in the resulting antichain. This decreases
the number of labels outside $A$, proving the claim by induction.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Construction of the flags}

For each external edge $a=(i,j)$ put a directed transfer of weight $s_a$
from wire $j$ to wire $i$, with straight wire segments of weight one.
The local orders are those above. Use decreasing head positions for
a common tail, and increasing tail positions for a common head even
for comparable pairs. These orders are transitive on each wire.
Indeed the argument of Lemma~\ref{lem:word} applies to incomparable
pairs, while comparable edges on the same end have identical
comparisons with any edge incident at the opposite end of the wire
by the two extra rectangles. The resulting directed path network is
acyclic because each transfer strictly decreases wire index.
Form its path matrix with rows indexed by input values $x_j$ and
columns by output positions $i$. On an antichain of allowed transfers
this is the permutation matrix of $x$ multiplied on the right, in word
order, by the elementary matrices $1+s_{(i,j)}E_{ji}$.

The general path matrix is in the opposite chart since any nonempty
path moves strictly down in position and original value. At every
edge in the interval the entry is the direct parameter if external,
and zero if internal. Indeed a longer path at such an entry would give
a chain of at least two external arrows in an available rectangle,
contrary to the first observation applied successively.

Consider the maximal minors using all rows above the value cut
(values greater than $q$). In the path expansion only vertex-disjoint
families contribute, by the usual sign-reversing interchange of tails
at an intersection. A contributing transfer set is an antichain.
Two comparable transfers have a common endpoint, with no transfer
of the opposite direction between them on that wire. They cannot
both be used by a disjoint family. For a given antichain of transfers,
its monomial coefficient can therefore be computed with all other
variables set to zero. In the resulting ordered product an exterior
basis vector either stays as it is, or moves a high bit from the
larger position to the smaller when that position is empty, with
coefficient $\pm s_a$. Thus a monomial using exactly the indicated
antichain occurs precisely when all those steps are active, and then
it has coefficient $\pm1$ at the final high set.

For support $Y$ Lemma~\ref{lem:maximum} gives a unique nonvanishing
monomial at the greatest high set $F_q(\theta(Y))$. All other nonzero
minors have weakly smaller column sets in the prefix order. The rank
on any prefix of columns equals the maximum number of columns of that
prefix in a nonzero maximal minor, by extension of an independent
set to a basis. This proves all the rank equalities for the cell of
$\theta(Y)$, simultaneously for every cut and every choice of nonzero
parameters. The flags therefore lie in $S_{x,v}$, with arbitrary
external coordinates and zero internal coordinates. The closed embedding
in edge coordinates proves Theorem~\ref{thm:external}.
\Needspace{8\baselineskip}
\section{The slice in the internal directions}\label{sec:internal}

For completeness we give a direct chart proof of the internal
statement \cite[Propositions 6.1 and 6.4]{BBDVW}. We need only
diamond closure here. In particular this proof works over any field.

\begin{lemma}\label{lem:internal}
In the embedding of Lemma~\ref{lem:embed} one has
\begin{equation}\label{eq:internal}
 S_{x,v}\cap V_C=S_{x,z}.
\end{equation}
\end{lemma}
\begin{proof}
Only the internal implication of the triangle rule is used below.
It holds under diamond closure alone. On $S_{x,z}$, an omitted
entry is a sum of path products on $C$.
If the entry is an edge in $E$, every such path forces the edge
itself to lie in $C$ by the triangle rule. This gives the inclusion
from right to left.

For the converse take a chart matrix $M$ with all $H$ entries zero.
By Lemma~\ref{lem:embed} any nonzero off-pivot entry $X_{kh}$
implies there is a path of edges in $C$ from $k$ to $h$. We argue
by induction on $\ell(v)-\ell(x)$. A permutation matrix gives the
assertion at once. Otherwise let $i$ be the first non-unit column,
and $j>i$ least with $c=X_{ij}\ne0$. In fact $(i,j)\in C$ since a
nonzero path product with more than one step would contradict minimality
of $j$. Put $A=x_i$, $B=x_j$, $y=x(i,j)$.

We change the flag by upper triangular row operations and change
its representative by upper triangular column operations to obtain
an opposite-cell matrix at $y$ in the same Schubert cell. First
subtract row $B$ divided by $c$ from row $A$. Divide column $i$ by $c$,
use it to clear row $B$ in all later columns, then multiply column
$j$ by $-c$. The matrix is now unit lower triangular in the dot order
of $y$. Indeed the only new off-pivot entries, or changes to old
ones, are described below. Write absent $X$ entries as zero.
\[
\begin{array}{c|c|l}
 \text{column}&\text{row}&\text{entry}\\\hline
 i&x_l,\ l>j&X_{il}/c\\
 j&x_l,\ l>j&X_{il}-cX_{jl}\\
 i<k<j&A&-X_{kj}/c\\
 i<k<j&x_l,\ l>j&X_{kl}-X_{kj}X_{il}/c
\end{array}
\]
Here row $A$ now has pivot in column $j$, row $B$ in column $i$.
Rows $x_k$ for $i<k<j$ have not changed. To clear entries above
the pivots in value order, use these unchanged rows as pivot rows
for $k=j-1,\ldots,i+1$ in that order, then row $B$. This uses only
upper triangular row operations. In the last two lines, the possible
corrections replace $X_{kj}$ by a sum of path products from $k$ to
$j$ (depending on the row). Indeed a term introduced from column
$h>k$ is multiplied by $X_{kh}$, and an old entry $X_{hl}$ above
the pivot in value order is always zero. Row $B$ clears entries
only in column $i$. Thus a nonzero correction term requires a path
in $C$ from $k$ to $j$.

We need one fact about the first non-unit column. If $l>j$,
$X_{il}\ne0$, $i<t\le j$, $x_i<x_t<x_l$ and $(t,l)$ is an
available edge at $x$ with $(i,t)\in C$, then
\begin{equation}\label{eq:pivot}
                         (t,l)\in C .
\end{equation}
To prove this, call a cut with $r_x=r_v$ a zero. In the rectangle
of $(i,l)$ all zeros satisfy $p\ge j$ since for $p<j$ the pivot
formula of Lemma~\ref{lem:embed} would give $X_{il}=0$. They
also satisfy $b<x_t$ by availability of $(t,l)$. From the dots
strictly between $i,l$ in both orders discard any dot $u$ with
$u>p,\ x_u\le b$ at one of these zeros. We claim there is an
all-internal path from $i$ to $l$ through retained dots with first
step ending at or after $j$.

Indeed, for any nonzero entry between retained dots (including
$i,l$) whose swap is unavailable, take a zero $(p,b)$ in its
rectangle of least first coordinate. In the pivot formula all
intermediate dots $h$ of any term satisfy $h\le p,\ x_h>b$.
Such a dot cannot have been discarded. A zero $(p',b')$ discarding
it would have $p'<h\le p,\ b'\ge x_h>b$ and would itself belong
to the current rectangle. In fact for current endpoints $a,d$,
$p'<a$ would discard $a$ and $b'\ge x_d$ would discard $d$.
Thus $a\le p'<d$ and $x_a\le b'<x_d$. This contradicts minimality of $p$. Expanding
recursively gives the claimed path, since nonzero edge entries
are internal and all earlier entries in column $i$ vanish.

If the path uses $t$, the triangle rule proves \eqref{eq:pivot}.
Otherwise let $w$ be its first dot with $x_w>x_t$. If this is
its first step from $i$, insert $t$ into that step and again
use the triangle rule. In every other case the path up to $w$
has form $i,k_1,\ldots,k_r,w$ with $t<k_1$ and
$x_{k_r}<x_t$. In the rectangle of $(i,w)$ the zeros all have
$p\ge k_1$ and $b<x_{k_r}$. In fact a zero with $p<k_1$
would have $b<x_{k_1}$ by retention and contradict the first
edge. If $p<k_r$ retention gives $b<x_{k_r}$, and otherwise
this follows from the last edge.

Apply the successive swaps of the path on $k_1,\ldots,k_r$
alone in \emph{reverse} order. Every subword is available.
On a consecutive run its rank increment at a position cut
within the run is one from the value of the last dot at or
before the cut up to, but excluding, the last value of the run.
A zero there would force the next dot to be above the value
cut by retention, contradicting the intervening edge.
All subwords give internal vertices by diamond closure, using
the squares from deleting two letters. Inserting either end
step of the path in this reverse order has the same properties.
At the result of the inner run the dots $i,t,k_1,w$ have
relative type $1324$, since $k_1$ now carries $x_{k_r}$.
Both steps through $k_1$ are internal by those insertions.
The step $i\to t$ is still internal by disjoint diamonds, since
its rectangle is before the run. Within the rectangle of $(i,w)$
all the zeros, and all changes of ranks in the inner run, have
$p\ge k_1,\ b<x_{k_r}$. Relative $3412$ is therefore available,
since its increment is at most one and avoids this corner.
Now $3124,1423,2314$ are internal. Diamonds successively give
$3214,2413$ and then $3412$ internal. Thus $1342$ is internal.
This is the swap $(t,w)$ on the four dots. Undoing the disjoint
inner run decreases the permutation, so $x(t,w)$ is internal.
The rest of the original path and the triangle rule give
\eqref{eq:pivot}.

We check that every nonzero edge entry at $y$ is internal. In this
check only edges available below $v$ at $y$ are considered.
For a swap disjoint from $(i,j)$ with nonzero original entry, the
two swaps give an upward diamond, so its top is internal.
For a contribution $-cX_{jl}$ to the entry at $(j,l)$ we have
$x_l>B$ and $x(j,l)<y(j,l)$. Hence $(j,l)$ is an edge at $x$,
internal when $X_{jl}\ne0$, and the diamond with $y$ gives the
assertion.
For $(i,l)$ or $(j,l)$ with $l>j$ arising from $X_{il}\ne0$,
if $x_l>B$ the relevant endpoint lies above $x(j,l)$, which is
internal by \eqref{eq:pivot} with $t=j$. The diamond with $y$
then suffices. If $A<x_l<B$, only $(j,l)$ is upward, and its
endpoint lies above $x(i,l)$. The latter is internal since
$X_{il}\ne0$ and the edge is available. Again use the diamond.
For $(k,j)$ with $i<k<j$ an
upward edge requires $x_k<A$. In this case
$x(k,j)<y(k,j)$, so a path in $C$ from $k$ to $j$ forces
$x(k,j)$ internal by the triangle rule. The diamond with $y$
gives $y(k,j)$ internal as well.

It remains to consider a contribution to $(k,l)$ with
$i<k<j<l$ from a path in $C$ from $k$ to $j$ and $X_{il}\ne0$.
If $x_k>A$, then $x_k<B$ by the path to $j$, hence $(i,k)\in C$.
Apply \eqref{eq:pivot} with $t=k$ to see that $x(k,l)$ is
internal, and use the disjoint diamond.
If $x_k<A$, then $x_k<A<x_l$ and both $(k,j),(j,l)$ at $y$ are
available. They are internal by the two arguments just given, which
also apply when their final matrix entries happen to vanish. The
triangle rule at $y$ finishes the check.

The new matrix therefore satisfies the same hypothesis for
$[y,z]\subseteq[y,v]$. By induction its Schubert cell lies below
$z$. This is also the cell of the original matrix, as required.
\end{proof}
\Needspace{8\baselineskip}
\section{Hyperbolic localization on the slice}\label{sec:action}

\begin{theorem}\label{thm:action}
Suppose there are integers $b_e$ such that
\[
 b_e>0\ \ (e\in H),\qquad b_e<0\ \ (e\in C),\qquad
 (X_e)\longmapsto (s^{b_e}X_e)\ \text{preserves } S_{x,v}
 \quad\text{for all }s\in\Gm .
\]
Then \eqref{eq:target} holds. There is no requirement that this action
preserve every Schubert stratum.
\end{theorem}

\begin{proof}
Let $S=S_{x,v}$, and let $K=\IC_S$ be normalized to be constant in
degree zero on the smooth locus. We recall the geometric facts used below.
The slice has dimension $d$ and is normal. Its intersection complex
is the restriction of the equally normalized Schubert intersection
complex, by the local product chart at $x$. Its stalk polynomial
on the cell of $a$ is $P_{a,v}$, with $q$ recording a Tate class in
degree two. The open Richardson variety cut out in the opposite cell
at $x$ by the cell of $a$ has counting polynomial $R_{x,a}$.
For the local product, the point count and the Frobenius action
on stalks see \cite[\S4.1, especially Corollary 4.1]{Proudfoot},
and compare \cite[\S4]{BBDVW}. In particular the local product
is a nonempty open subset of the Schubert variety isomorphic to
$\A^{\ell(x)}\times S$. This gives irreducibility and dimension
as well. The stalk calculation at a permutation flag applies at each
rational point of the corresponding cell, since the split upper
triangular group acts transitively on the rational points and the
canonical intersection complex is equivariant for that action. Normality follows from normality of Schubert varieties,
or one may apply localization after closed pushforward to $\A^E$.

We may use the split finite-field models and take alternating traces
of geometric Frobenius on $\overline{\mathbb Q}_\ell$-cohomology,
with $\ell$ different from the characteristic. If the assumed
diagonal action is initially
given over $\CC$, it works over all sufficiently large characteristics.
Indeed the rank equations and substitutions of Lemma~\ref{lem:embed}
are integral. Each transformed equation vanishes on their common
zero locus with $s$ invertible, so some power belongs to their ideal
over $\CC[s,s^{-1},(X_e)]$. The ideal membership identities may be
taken over $\QQ$ by linear algebra. Clearing the finitely many
denominators suffices. Equality of polynomial expressions at all
powers of one sufficiently large finite field gives polynomial equality.

Only the origin is fixed by this action. Its attracting and repelling
loci are $S\cap V_H=V_H$ and $S\cap V_C=S_{x,z}$, respectively,
by Theorem~\ref{thm:external} and \eqref{eq:internal}. Write $i$ and $j$
for their inclusions into $S$. The intersection complex is equivariant
for any algebraic torus action on $S$ because the pullbacks
under the action and projection agree on the smooth locus with their canonical
identification and are the corresponding intermediate extensions
up to shift. Thus Braden's hyperbolic localization theorem
\cite[Theorem 1 and the contraction isomorphisms (1)]{Braden},
in the form for an isolated fixed point, gives a Frobenius-compatible
isomorphism
\[
 R\Gamma_c(V_H,i^*K)\simeq R\Gamma(S_{x,z},j^!K).
\]
Indeed the left complex is the costalk at the origin of $i^*K$
and the right complex is the stalk there of $j^!K$, by contraction.
Braden's natural map from the latter to the former is an
isomorphism. All maps are defined over the base field.
By the Grothendieck--Lefschetz trace formula and Theorem~\ref{thm:external}, the trace on the left is
$\sum_{Y\subseteq H}(q-1)^{|Y|}P_{\theta(Y),v}(q)$. On the other hand
the trace on $R\Gamma_c(S_{x,z},j^*K)$ is
$\sum_{a\in I}R_{x,a}(q)P_{a,v}(q)$ by stratification into open
Richardson varieties. Verdier duality and
$\mathbb D K=K[2d](d)$ give the trace on the right of the
isomorphism by replacing $q$ by $q^{-1}$ in this last sum and
multiplying by $q^d$. To see the substitution explicitly, take traces
for every power of Frobenius over a fixed base field of size $q_0$.
If the compactly supported trace is $\sum c_k(q_0^r)^k$ on the
$r$-th power, independence of the sequences $\alpha^r$ for distinct
nonzero eigenvalues shows that the virtual multiplicity of $q_0^k$
is $c_k$, with all other virtual multiplicities zero. Duality
inverts these eigenvalues and the shift and twist supply the factor
$q_0^{rd}$. This proves \eqref{eq:target}.
\end{proof}

\begin{corollary}\label{cor:signs}
Each of the following conditions suffices for the polynomial conjecture.
\begin{enumerate}
\item Orient the edges on positions $i,j$ associated to $(i,j)\in E$
from $i$ to $j$ for $H$ and from $j$ to $i$ for $C$. The directed graph
is acyclic.
\item The slice is preserved by the dilation
\begin{equation}\label{eq:dilation}
        (X_C,X_H)\longmapsto (X_C,sX_H).
\end{equation}
\item The bottom is smooth in the Schubert variety of $v$, or
equivalently $|E|=d$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first case assign strictly increasing integers along the arrows
by a topological ordering. If position $i$ gets $b_i$, use
$t_{x_i}=s^{b_i}$ in $T$. In the second case compose $\delta_{s^n}$
with the cocharacter $t_k=s^{-k}$. The weights
on $C$ are $x_i-x_j<0$ and those on $H$ are $n+x_i-x_j>0$.
In the third case Lemma~\ref{lem:embed} gives a closed subvariety
of $\A^E$ of dimension $|E|$, which must be the whole space. Apply
the second case.
\end{proof}

\begin{example}\label{ex:cycle}
Take $x=1324$, $z=4123$, $v=4312$. Here $I$ consists of
$1324,1423,3124,4123$. At $x$ the internal edges are $(1,2),(2,4)$
and the external edges $(1,3),(3,4)$. The internal pair has the unique
common successor $4123$ in the interval. The following table checks
the external condition at every element of $I$.
\[
\begin{array}{ccc}\toprule
 a & H_a & \text{unique common successor in }[a,v]\\ \midrule
 1324 & 1342,2314 &4312\\
 1423 & 1432,2413 &3412\\
 3124 & 3142,3214 &3412\\
 4123 & 4132,4213 &4312\\ \bottomrule
\end{array}
\]
The graph in Corollary~\ref{cor:signs} has the cycle
$1\to3\to4\to2\to1$. Thus the first criterion need not hold, even
though $|E|=4=d$ and the last criterion applies.
\end{example}

\Needspace{8\baselineskip}
\section{A reduction by simple descents}\label{sec:lift}

Write $\mathcal D(x,z,v)$ for invariance under \eqref{eq:dilation}.
The following reduction applies for every $n$.

\begin{proposition}\label{prop:raise}
Let $s=(r,r+1)$ with $xs>x$ and $vs<v$. Put $y=xs$ and
\[
 z'=\begin{cases} z&y\le z,\\ zs &y\not\le z.\end{cases}
\]
Then $[y,z']$ is a hypercube decomposition of $[y,v]$, and
\[
 \mathcal D(y,z',v)\quad\Longrightarrow\quad\mathcal D(x,z,v).
\]
The same assertions hold with left multiplication throughout.
\end{proposition}

\begin{proof}
We first treat right multiplication. We recall why both maps
$w\mapsto\min(w,ws)$ and $w\mapsto\max(w,ws)$ preserve order. They
leave all prefix ranks except the $r$-th unchanged. With
$A=r_w(r-1,b)$ and $D=r_w(r+1,b)$ the new ranks at $(r,b)$ are
$\max(A,D-1)$ and $\min(A+1,D)$, respectively. These are increasing
in both arguments. In particular $bs\le v$ for each $b\le v$.
On the flag side, changing the
$r$-space while fixing all other spaces of a flag in the Schubert
variety of $v$ keeps the flag inside that variety. Indeed the rank
bound at $r$ is implied by the bounds at $r-1,r+1$ and the fact
that a rank increases at most by one at each step, since
$v_r>v_{r+1}$.

An edge $x\to b$ other than $x\to y$ corresponds bijectively to
$y\to bs$ in the interval. Conjugating its transposition by $s$
just exchanges the two adjacent position names, preserving their
order unless the transposition is $s$ itself. In the flag chart, replace
column $r$ by column $r$ minus $T=X_{r,r+1}$ times column $r+1$,
then exchange these columns. The result lies in $S_{y,v}$ and this
identifies $S_{x,v}$ with $\A^1\times S_{y,v}$, as one checks by
undoing the operations. The new entries in edge coordinates are the
old ones up to relabeling except for the changes given by
\begin{equation}\label{eq:col}
 X_{r,k}\ \longmapsto\ X_{r,k}-T X_{r+1,k}\qquad
 (k>r+1,\ x_k>x_{r+1}).
\end{equation}
Here the arrow means the expression for the corresponding new entry.
Whenever the left entry is an edge coordinate, both factors on the
right are edge coordinates as well.

If $y\le z$, the smaller interval inherits the two axioms at once.
For $b$ as above, $b\le z$ if and only if $bs\le z$. If $b<bs$,
this follows by diamond closure applied to $x,y,b,bs$. If $b>bs$,
the edge to $b$ swaps $r$ with a later position $k$ whose value
exceeds $x_{r+1}$, or an earlier position $k$ of value less than
$x_r$ with $r+1$. In each case the swap is the long side of an
increasing triple with one short side $s$. The other short side
has endpoint below $bs$. Thus $bs\le z$ implies $b\le z$ by the
triangle rule of Section~\ref{sec:slice}. The reverse implication
follows from $bs<b$.

Suppose instead that $y\not\le z$. Every $a\in I$ has $as>a$.
Indeed $as<a$ would imply $xs\le a$ by lifting. In particular
$zs>z$. Right multiplication by $s$ identifies $I$ with $[y,zs]$.
To see surjectivity, $y\le b\le zs$ implies $b\not\le z$ and hence
$bs<b$ and $x\le bs\le z$ by the lifting property. Explicitly, applying
the minimum map gives $x\le\min(b,bs)\le z$, and this minimum
cannot be $b$. On elements
with $s$-ascent the operation preserves order, and the inverse
on the images does too. It follows that the correspondence of
outgoing edges other than $s$ preserves their internal or external
status at every $a\in I$. A diamond with three vertices in $[y,zs]$
pulls back to a diamond at $a\in I$. In fact both middle vertices
have $s$-descent, so the last two edges cannot be labeled $s$ and
stay upward after multiplying on the right. This proves diamond closure.

It remains to check the cubes in this second case. Fix $a\in I$.
For $D\subseteq H_a\setminus\{as\}$ take a flag in the external
slice at $a$ of support $D$. Work over an algebraically closed
field for this argument. After exchanging the two columns its
cell is
\begin{equation}\label{eq:swapped}
                         \theta_a(D)s .
\end{equation}
Here are the details. Let the $r$-th column vary by adding $\tau$
times column $r+1$. This changes only the $s$ coordinate among the
edge entries, since $s$ is external and every product in
\eqref{eq:col} then has its second factor internal by the triangle
rule. The cell is constant for $\tau\ne0$ by
Theorem~\ref{thm:external}. The possible $r$-spaces form a projective
line. On that line exactly one point has one cell label and all other
points have the other, with the two labels related by $s$. Indeed the
standard flag induces a filtration on the two-dimensional quotient
of the $(r+1)$-space by the $(r-1)$-space, and there is a unique
line at the first jump. The exceptional point must be $0$ or
$\infty$. Exchanging the columns goes from $0$ to $\infty$,
which proves \eqref{eq:swapped}.

Consequently $\theta_a(D)s\le\theta_a(D')s$ when $D\subseteq D'$,
by specializing the extra entries to zero and using the Schubert
rank inequalities. If two members $b,c$ of $H_a\setminus\{as\}$
are comparable, say $b<c$, the same argument with $D=\{b\}$ and
$D'=\{b,c\}$ gives $bs<cs$. Thus an antichain at $as$ lifts to
an antichain at $a$. Applying right multiplication to its cube
gives a cube with upward edges by \eqref{eq:swapped} and the
specialization just proved. For uniqueness, only a composable
pair can have two upward square completions. Such a pair at $as$
uses an increasing triple that cannot contain both $r$ and $r+1$.
It therefore remains composable at $a$, and two completions below
$v$ would give two there as well by $s$-stability. Higher vertices
are unique by the common-neighbor argument in Lemma~\ref{lem:word}.

In both cases the established color correspondence and the triangle
rule show that \eqref{eq:col} is homogeneous for the external grading
if $T$ is given its original color. Thus the displayed product of
charts intertwines the dilation with the corresponding action on the
two factors. This proves the implication.

Finally inversion preserves the Bruhat order and graph. On the chart,
the matrix $M^{-1}$, now with row and column roles interchanged,
identifies $S_{x,v}$ with $S_{x^{-1},v^{-1}}$, by inversion of
the upper triangular double cosets and the echelon conditions.
Each inverted edge entry is a sum of products along increasing
paths between its two original dots. Every path between the endpoints
of an available edge has total color equal to that edge's color by
repeated use of the triangle rule. Thus inversion also intertwines the
dilations, proving the left-handed assertion.
\end{proof}

\Needspace{8\baselineskip}
\section{A path grading theorem}\label{sec:grade}

To compare formulas for an omitted entry, we will grade the paths
that can occur in their difference. The path theorem applies to
arbitrary intervals and all pairs of dots increasing in both orders,
including pairs that do not give an edge. We work with the rank slack
$f(p,b)=r_v(p,b)-r_x(p,b)$. A zero means a cut where $f=0$.

Fix $s<t$ with $x_s<x_t$, and restrict attention to the rectangle
$[s,t)\times[x_s,x_t)$ of cuts. Suppose its zeros are partitioned
into two nonempty sets $A,B$ with
\begin{equation}\label{eq:split}
 r=\max_A p < a=\min_B p,\qquad D=\max_B b < Q=\min_A b.
\end{equation}
We call this a \emph{split}. A \emph{dot} is a position together
with its value. A dot $i$ strictly between the endpoints in both orders
is admissible if
\[
  i\le p\ \Rightarrow\ x_i\le b\quad((p,b)\in A),\qquad
  i>p\ \Rightarrow\ x_i>b\quad((p,b)\in B).
\]
Include $s,t$ as admissible dots. A path for the split is a chain
from $s$ to $t$ of admissible dots, increasing in both orders, with
all consecutive pairs in $E$. Its degree is its number of external
steps. These are chains of dots in the fixed permutation $x$.

\begin{theorem}\label{thm:grade}
For every split there is a path. All paths for that split have the
same degree, which is either zero or one.
\end{theorem}

\Needspace{14\baselineskip}
\begin{example}\label{ex:split}
\leavevmode\par
\begin{minipage}[t]{0.35\linewidth}
\vspace{0pt}
\centering
\begin{tikzpicture}[x=1.02cm,y=1.02cm,>=stealth,font=\small]
 \draw[slate!18,step=1.02cm] (1,1) grid (4,4);
 \draw[->,slate] (.63,.63)--(4.54,.63) node[midway,below=11pt]{position};
 \draw[->,slate] (.63,.63)--(.63,4.54) node[midway,above=10pt,rotate=90]{value};
 \foreach \k in {1,2,3,4}{
  \node[below,slate] at (\k,.65) {$\k$};
  \node[left,slate] at (.65,\k) {$\k$};}
 \draw[teal,line width=1.1pt,->] (1,1)--(2,3) node[midway,left=1pt] {$C$};
 \draw[ink,densely dashed,line width=1.1pt,->] (2,3)--(4,4) node[midway,above] {$H$};
 \draw[ink,densely dashed,line width=1.1pt,->] (1,1)--(3,2) node[midway,below] {$H$};
 \draw[teal,line width=1.1pt,->] (3,2)--(4,4) node[midway,right=1pt] {$C$};
 \foreach \r/\b in {1/1,2/3,3/2,4/4} \fill[ink] (\r,\b) circle (1.8pt);
 \node[teal] at (1.5,3.5) {$\times$};
 \node[above=1pt,teal] at (1.5,3.5) {$A$};
 \node[teal] at (3.5,1.5) {$\times$};
 \node[right=1pt,teal] at (3.5,1.5) {$B$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.61\linewidth}
\vspace{0pt}
Take $x=1324$, $z=3142$, $v=3412$. The two internal
edges at $x$ commute and complete to $z$. The external
endpoints $1423,2314$ have unique common upper neighbor
$2413$. At the other three vertices of $I$ there is only
one external edge each, so this is a hypercube decomposition.

In the rectangle from $1$ to $4$ the sole zeros are $A=\{(1,3)\}$
and $B=\{(3,1)\}$. A cross in the figure lies just above and
to the right of the cut indices. Both paths shown have degree one.
The equations at the two cuts are
\[
 X_{14}=0,\qquad X_{14}=X_{12}X_{24}+X_{13}X_{34}.
\]
Scaling the external coordinates multiplies both products by
the same factor. Section~\ref{sec:schur} uses this principle
for arbitrarily large rectangles.
\end{minipage}

\smallskip
The ordinary Kazhdan--Lusztig recurrence independently gives
$P_{1324,3412}=1+q$, as predicted by the calculation in Section~1.2.
\end{example}

For admissible dots
$i<j$ with $x_i<x_j$, the pair is an edge precisely when
\begin{equation}\label{eq:steps}
 x_j\le \min_{\substack{(p,b)\in A\\p\ge i}} b,\qquad
 j\le \min_{\substack{(p,b)\in B\\ b\ge x_i}} p ,
\end{equation}
with empty minima interpreted as infinity. This follows by testing
whether the step rectangle contains a zero. For example, at an
$A$-zero with $p\ge i$ we already have $x_i\le b$, and $x_j>b$
would force $j>p$. A possible first dot after $s$ therefore has
$i\le a,\ x_i\le Q$, and a possible last dot before $t$ has
$j>r,\ x_j>D$. Conversely these two boxes consist entirely of
admissible dots, with the indicated incident edge, among dots strictly
between $s,t$ in both orders. A step shortcutting several steps preserves
the degree by the triangle rule, whenever the shortcut is available.

If an admissible internal dot $k$ has $k\le r,\ x_k\le D$, the
restriction to $(k,t)$ is still a split. In fact on that rectangle
the limits $r,D$ stay unchanged, and $Q,a$ can only increase.
Any path for the restricted split can be preceded by $s\to k$.
The analogous assertions hold at the other end when $j>a,\ x_j>Q$.
Restriction preserves admissibility on the remaining dots.
In the first case each removed $A$-zero has $p<k$ and each
removed $B$-zero has $b<x_k$. We will also use the two symmetries of the picture. Inversion
interchanges the orders of position and value, and exchanges $A,B$.
The operation $w\mapsto w_0w^{-1}w_0$ exchanges the ends of a path
and keeps the roles of $A,B$ fixed. Both preserve degrees.

\Needspace{5\baselineskip}
\subsection{Two local checks}

For a list of selected positions, the projected slack at $(i,j)$ is
the minimum of $f(p,b)$ over the cuts with precisely $i$ selected
positions $\le p$ and $j$ selected values $\le b$. We only need
$1\le i,j<m$ for $m$ selected dots. It can be capped at
$\min(i,m-j)-r_{\hat x}(i,j)$, where $\hat x$ is the relative
permutation. After any rearrangement of these dots, membership below
$v$ is exactly the test that the relative rank increments are bounded
by these entries. All other dots cancel from the comparison.

\begin{lemma}\label{lem:tiny}
The following tests hold at any member of the ideal. Here the letters
on a path are relative positions.
\begin{enumerate}
\item For $1324$, suppose the relative permutation $3412$ is available
below $v$. Let $m_1,m_2$ be the degrees on $124$ and $134$. Then
\[
 (m_1,m_2)\in\{(0,0),(1,1),(2,0),(0,2)\}.
\]
The pair $(2,0)$ is possible only if the projected slack is zero at
$(1,3)$ and positive at $(3,1)$. The pair $(0,2)$ requires the reverse.
\item For $12435$, suppose the projected slack is zero at $(2,4)$ and
$(3,1)$ and positive everywhere else except possibly at $(1,4),(4,1)$.
The paths $1245$ and $135$ have equal degree at most one.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case the projected slack is one away from the two
corners, by the stated availability and the cap. According to the
corner slacks in the order $(1,3),(3,1)$, the upper bound on these
four positions is the rank matrix of
\[
 \begin{array}{c|cccc}
  \text{corner slacks}&(0,0)&(0,1)&(1,0)&(1,1)\\ \hline
  \text{relative top}&3412&3421&4312&4321 .
 \end{array}
\]
For $4321$ both degrees are the color of the long edge. Otherwise
name the four short edges
\[
  a=(1,2),\quad b=(2,4),\quad c=(1,3),\quad d=(3,4).
\]
The endpoints are an antichain. The cross pairs, one edge from
each route, have the available common successors displayed below.
\[
\begin{array}{c|cccc}
 \text{pair}&a,c&a,d&b,c&b,d\\ \hline
 \text{successor}&3214&3142&2413&1432.
\end{array}
\]
Each of these has an edge to $3412$. If three short edges are
internal, two entries of the table are internal and share the
endpoint of the repeated edge below them, so diamond closure
gives $3412$ internal. This rules out exactly one external edge.

For relative top $3412$ neither pair $a,b$ nor $c,d$ has a common
upper neighbor available. For top $3421$ the two pairs have the
respective common upper neighbors $3421$ and $2341$. Hence if
$c,d$ are external and $a,b$ internal the diamond on $a,b$ is
impossible. No three can be external. Indeed an external pair
$a,b$ already exhausts the relative top and cannot be extended
within these positions. All cube vertices stay on them by
Lemma~\ref{lem:word}. If $c,d$ and exactly one of $a,b$ are
external, use the cube condition at the remaining internal endpoint.
At $3124$ the edges to $3214,3142$ are external and incomparable,
and have both $3241$ and $3412$ as common upper neighbors.
At $1423$ the analogous pair $2413,1432$ has both $2431$ and
$3412$. In either case the two successors in the pair are
external because they dominate the endpoints of $c,d$, respectively.
This contradicts uniqueness.
This leaves just the stated exception $(2,0)$. Reversing both
orders gives the case $4312$.

For $12435$ the path $135$ has degree at most one. Its two
three-cycle orders are obstructed by $(3,1)$ and $(2,4)$,
respectively. Insert $2$ into the first step by the triangle
rule. On positions $2,3,4,5$ we now have $1324$ with only the
first corner zero. Part~1 compares $235$ and $245$, and its only
possible exception would require $235$ to have degree two. This
proves part~2.
\end{proof}

As a finite check, one may also enumerate the four and the 32 possible
capped slack arrays, respectively, testing the necessary diamond and
cube conditions in each case.

\Needspace{5\baselineskip}
\subsection{Paths that stay on one side}

Call a path of type $A$ if every interior dot $i$ satisfies
$i\le a,\ x_i>D$. Type $B$ means $i>r,\ x_i\le Q$. The types are
exchanged by inversion. Two-step paths have both types.
A path of type $A$ exists exactly when
\begin{equation}\label{eq:goodA}
 \text{for every } (p,b)\in A
 \text{ there is a dot in }(p,a]\times(D,b].
\end{equation}
Here a dot in a rectangle means $(i,x_i)$ lies there. Necessity
follows by considering the step crossing position $p$. For sufficiency
start at $s$. At a current dot $i\le r$ let $b$ be the smallest
second coordinate among the $A$-zeros with $p\ge i$, and choose
the greatest $p$ at this $b$. Take the dot of greatest position
in $(p,a]\times(D,b]$. This is an edge by \eqref{eq:steps}.
The new value exceeds the previous one because a later position
with value in the preceding range would contradict the preceding
maximal choice. The new dot is
admissible by the same minimum test, and is after $p$. Continue until
the current position exceeds $r$, then take the edge to $t$.
The identical argument works starting at a dot $k\le r,\ x_k\le D$
if \eqref{eq:goodA} holds for the $A$-zeros with $p\ge k$, using
only the displayed dots after $k$.

\begin{lemma}\label{lem:one}
Each path of type $A$ or $B$ has degree at most one.
\end{lemma}
\begin{proof}
Consider type $A$, and remove all possible shortcuts, leaving a
path with $m$ steps. On the $m+1$ dots in increasing order, now
numbered $0,\ldots,m$, the only projected $B$-zero is $(m,1)$.
An $A$-zero projects to $(h,k)$ with $h<k$, since there is no
zero in a step rectangle and all dots are admissible. For $m=2$
both step orders are therefore obstructed, which excludes two
external steps. For $m\ge3$ the lack of two-step shortcuts forces
an $A$-zero at every $(h,h+1)$, $1\le h<m$.

Write $s_i=(i-1,i)$ in this relative numbering. Every proper
subword of $s_1\cdots s_m$ is available. On each consecutive run the
rank increment is one on the lower triangle of its square, including
the diagonal, and zero elsewhere. This avoids the $A$-zeros, and
only the full word meets $(m,1)$. If there are at least two external
steps, take the forward subword of all internal steps. Its endpoint
$y$ is in the ideal by repeated diamond closure on subwords.
Inserting one external step gives an external edge at $y$, since
the result dominates the corresponding original external endpoint.
The insertions are incomparable by their respective diagonal rank
increments. If the omitted indices are $i_1<\cdots<i_h$, the
insertion edges at $y$ in this order are
$(i_j-1,i_{j+1}-1)$, where $i_{h+1}=m+1$, by moving the inserted
transposition past its following internal run.

For $h\ge3$, all pairs can be inserted in forward order. Their
unique pair completions and Lemma~\ref{lem:word} give the full
word as cube top, which is impossible. For $h=2$ the forward top
is again impossible, and the reverse product moves the value at
position $m$ of $y$ (the original value at $i_2$) to position
$i_1-1$, violating the projected zero at
$(i_1,i_1+1)$. This leaves no square, a contradiction.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Endpoint operations and a comparison}

We prove Theorem~\ref{thm:grade} by induction on $d(x,v)$, and
within this on the sum $(t-s)+(x_t-x_s)$. The assertion is vacuous
if the slack is identically zero. Below we describe two ways to
compare degrees using this induction.

\emph{Changing the first dot.}
Let $s\to k$ be internal, $k\le r$, $x_k\le Q$. Pass to
$y=x(s,k)$ in the ideal, using position $k$ as the new start with
value $x_s$. On the new rectangle the slack is unchanged, so the
split remains, with $A$ restricted to $p\ge k$, and $B$ unchanged.
This operation transports any path starting $s\to i$ with $i>k$
to one starting $k\to i$. It preserves the degree. Indeed the new
first step rectangle is contained in the old one. If $x_i<x_k$,
the two old edges to $i,k$ give a diamond with the new endpoint.
If $x_i>x_k$, use the triangle rule on $s,k,i$ and the diamond
on the old steps $(s,k),(k,i)$. In both cases the new endpoint is
above the other middle vertex of the diamond, and diamond closure
gives exactly the old color. Later steps use disjoint positions
after $k$ and keep their colors by the commuting diamonds.

A path beginning $s\to k\to i$ can itself be shortened by this
operation provided $i\le a$. Indeed the added part of the step
rectangle lies at positions $p<a$ and values $b<x_k\le Q$ and
has no zero. The new step has the color of the old second one by
the forward diamond. The same operations are available at the
other end and in the other coordinate by the two symmetries.
In particular on a type $A$ path one can contract an internal first
step when its first interior position is $\le r$, or an internal last
step when its last interior value is $>Q$. A path strictly later at
the first end, or strictly lower in value at the last end, respectively,
can be transported at the same time. One can also use an internal
edge off both paths when transporting them, without any shortening.

\emph{Comparing a detour.}
Consider a segment $u\to i_1\to\cdots\to i_h\to w$ with
$h\ge1$ and with all steps between the $i$'s internal. Suppose
$u< i_1<\cdots<i_h< k<w$ and
$x_u<x_k<x_{i_1}<\cdots<x_{i_h}<x_w$. Assume that on the
rectangle from $u$ to $w$ all zeros are on the $A$ side, that the
segment consists of admissible steps, and that the steps through
$k$ from $u$ to $w$ are available. If the segment has degree one,
the route $u\to k\to w$ also has degree one.

To see this, multiply the steps between the $i$'s in forward order
to get a member of the ideal. All subwords are available by the
lower-triangle calculation of Lemma~\ref{lem:one}. The dot $i_h$
now has value $x_{i_1}$. The two steps through $i_h$ have the
old first and last colors by inserting them into the word, using
diamond closure or domination of an external endpoint. The steps
through $k$ have unchanged colors since their rectangles are
disjoint from all the internal run increments, so the commuting
diamonds apply. On $u,i_h,k,w$ we have $1324$ and at least the
rank slack for $3412$. In fact the relative slack is positive
apart from possibly $(1,3)$. The internal run changed ranks only
at positions before $i_h$ and values at least $x_{i_1}$. Old
$A$-zeros within this rectangle are confined to the same region.
Indeed a zero before $i_h$ has second coordinate at least $x_{i_1}$ by
the first step and admissibility, and a zero at or after $i_h$
is excluded by the last step and admissibility. Now use
Lemma~\ref{lem:tiny}(1).

\Needspace{5\baselineskip}
\subsection{Proof when a path of one of the two types exists}

First, any two paths of the stated types agree. If both have two
steps, comparable middle dots give this by shortcuts. For incomparable
middle dots the relative $1324$ has both corner zeros and all the
other slacks positive by \eqref{eq:split}, so use
Lemma~\ref{lem:tiny}(1). Remove shortcuts from both paths. A
remaining type $A$ path of length at least three has first interior
position $\le r$ and last interior value $>Q$, since otherwise the
first or last interior dot gives a two-step path. If the other path
has type $B$, including the two-step case, use an internal first or
last edge of the type $A$ path to transport both by the endpoint
operation. Such an edge exists by Lemma~\ref{lem:one}. Induction
gives equality. For two longer type $A$ paths, contract at the
earlier first position or the larger last value, whichever gives an
internal step. A tie allows both paths to shorten. If both chosen
steps are external, they must be on different paths, which therefore
both have degree one. This proves the assertion using the symmetries
as well.

Fix now a type $A$ path $P$ with shortcuts removed, and let $R$ be
another path. Write $k,l$ for the first and last interior dots of
$R$. Suppose $k\le r,\ x_k\le D$. All continuations from $k$ have
the same degree by induction on the smaller rectangle.
Attach $k$ to the first interior dot $w$ of $P$ after $k$. There
is one because the last interior dot of $P$ has position $>r$.
This attachment is available by \eqref{eq:steps} since the preceding
position on $P$ is before $k$, $x_w>D$ and $w\le a$. We can thus
replace $R$ by the path through $k,w$ followed by the suffix of $P$.
If $w$ was the first interior dot of $P$, use the triangle rule.
Otherwise, if the first step of $P$ is internal, contract it and
transport the other path. If external, the prefix through $w$
has degree one, and every intervening step is internal. The detour
comparison applies to $s,k,w$ and that prefix, since $w\le a$
excludes all $B$-zeros and $x_k\le D$. This proves equality. The
case $l>a,\ x_l>Q$ follows by reversing the ends and exchanging
the two orders.

In the remaining case we can assume $R$ has neither type. Its
first and last dots must then be on opposite sides. By the symmetry
preserving type $A$ and exchanging ends, we may take
\[
 k\le r,\quad D<x_k,\qquad l>a,\quad x_l\le Q.
\]
The step $k\to l$ exists by \eqref{eq:steps}, so we can take
$R=(s,k,l,t)$. If $P$ uses just one interior dot $h$, then
$r<h\le a$ and $D<x_h\le Q$. If $x_k<x_h<x_l$, insert $h$ and
use shortcuts. If $x_h>x_l$, the five dots $s,k,h,l,t$ have
relative order $12435$, and their projected slack satisfies
Lemma~\ref{lem:tiny}(2) since an $A$-zero of first coordinate $r$ and
a $B$-zero of first coordinate $a$ give the two required zeros.
All $A$-zeros project to $(1,4)$ or $(2,4)$ and all $B$-zeros
to $(3,1)$ or $(4,1)$. For $x_h<x_k$ use the symmetry reversing
both orders, which gives the same five-dot case.

Let $P$ be longer, with first and last interior dots $i,j$.
If its last step is internal, contract at its last value $x_j>Q$
and transport $R$. Otherwise $P$ has degree one and all earlier
steps are internal. If $i<k$, contract the first step of $P$.
We may thus assume $k\le i$. Write $h$ for the last interior dot
of $P$ with $x_h<x_l$, provided such a dot exists. Since
$x_j>Q$, this is before $j$. There is an edge $h\to l$ by
\eqref{eq:steps}. Apply the detour comparison to the suffix from
$h$ to $t$ and the dot $l$, since $x_h>D$ excludes $B$-zeros and
all intervening dots have larger value than $x_l$. It follows that
the route from $i$ through $l$ to $t$ has degree one whenever
$x_i<x_l$, by shortcutting the prefix from $i$ through $h$ to $l$.
This shortcut is available by \eqref{eq:steps}.

It remains to compare the two routes to $l$. If $k=i$ we are
done. If $k<i$ and $x_k<x_i$, the route through $k,i$ to $t$
can be formed by inserting $k$ into $P$, since $s\to i$ is
available. The insertion has two internal steps. Apply the same
suffix argument with $k$ as first interior dot, which covers also
$x_i>x_l$. Finally if $k<i$ and $x_k>x_i$, on $s,k,i,l$ we have
$1324$ with no $A$-zeros and with $B$-zeros only at $(3,1)$ in
relative coordinates. Hence the two paths to $l$ have equal
degree by Lemma~\ref{lem:tiny}(1) because the lower branch starts with
an internal edge and cannot have degree two. This finishes the
case in which either type exists.

\Needspace{5\baselineskip}
\subsection{Proof when neither type exists}\label{sec:neither}

We continue the same induction. Call $(p,b)\in A$ a witness if
$(p,a]\times(D,b]$ contains no dot. Call $(p,b)\in B$ a witness
if $(r,p]\times(b,Q]$ contains no dot. Both kinds exist, by
\eqref{eq:goodA} and inversion. We need to keep track of more than
one witness on each side, since the largest first coordinate and
the smallest second coordinate need not occur at the same witness.

For $A$ keep only witnesses maximal for increasing $p$ and
decreasing $b$ simultaneously. For $B$ use increasing $b$ and
decreasing $p$. List the retained ones as
\[
 (p_i,q_i)\quad(1\le i\le m),\qquad
 (c_j,d_j)\quad(1\le j\le h),
\]
respectively. Within each list both coordinates strictly increase.
Every discarded $A$-witness has some $p_i\ge p,\ q_i\le b$,
and every discarded $B$-witness has some $c_j\le p,\ d_j\ge b$.
For each cell of the $m\times h$ grid define two boxes of dots by
\[
 U_{ij}=(p_i,r]\times(d_j,D],\qquad
 V_{ij}=(a,c_j]\times(Q,q_i].
\]
At least one of these two boxes is nonempty. Indeed the number
of $x$-dots in $(p_i,c_j]\times(d_j,q_i]$ equals the number of
$v$-dots there plus $f(p_i,d_j)+f(c_j,q_i)$ by the four corner
differences. Both summands are positive by the split. By the two
witness exclusions all the $x$-dots counted are in the two boxes.

Write $U_0$ for the dots strictly between $s,t$ in both orders
with $k\le r,\ x_k\le D$, and $V_0$ for those with $l>a,\ x_l>Q$.
Thus $U_{ij}\subseteq U_0$ and $V_{ij}\subseteq V_0$. Every
$k\in U_0$ can be the first interior dot of a path, and all paths
starting this way have the same degree, by applying induction
to the smaller split from $k$ to $t$. Dually the same holds at
the last end for $l\in V_0$. This proves existence. We now
identify a family of these starting and ending dots whose paths
all have the same degree.

\Needspace{5\baselineskip}
\paragraph{Comparing nearby boxes.}
If $k\in U_{ij},\ l\in V_{i'j'}$ and $i'\le i+1,\ j'\le j+1$,
there is a path with first and last interior dots $k,l$. Indeed
there is no witness in the rectangle from $k$ to $l$. An
$A$-witness there would have $p\ge k>p_i$, hence be dominated
by a retained witness with index $u>i$. But then
$b\ge q_u\ge q_{i'}\ge x_l$. The $B$ argument uses
$b\ge x_k>d_j$, which forces $p\ge c_{j'}\ge l$.

If the rectangle contains zeros on both sides, it has a smaller
split and induction gives a path from $k$ to $l$. If it contains
only $A$-zeros, for each such $(p,b)$ there is a dot in
$(p,a]\times(D,b]$, since it is not a witness. These dots are
strictly between $k,l$ in both orders. The greedy construction
for \eqref{eq:goodA} gives a path, stopping once the position
exceeds every remaining $A$-zero and then taking the step to $l$.
The case of only $B$-zeros follows by inversion. With no zeros
take the direct edge. In each case the path is admissible for the
original split, since any omitted zero imposes no further
restriction between $k,l$. Prepend $s$ and append $t$.

Mark a grid cell left if $U_{ij}$ is nonempty and right otherwise.
The left cells form an order ideal in the grid. Select one $k$
of greatest value from each maximal left cell, and one $l$ of
least value from $V_{ij}$ for each minimal right cell. If both
marks occur, all the paths starting or ending at these selected
dots have a common degree $d_*$. To see this, order the maximal
left cells by increasing first coordinate. Consecutive ones
$(i,j),(i',j')$ have $i<i',\ j>j'$. The cell $(i+1,j'+1)$
is minimal right and the preceding comparison joins it to both.
Each minimal right cell has a predecessor which is left, and
is thus joined to a maximal left cell dominating that predecessor.
This also shows that each selected dot is joined to at least
one on the other side. If all cells have one mark there is just
one selected dot, and $d_*$ is defined using it.

\Needspace{5\baselineskip}
\paragraph{Paths from the two corners.}
At cell $(m,1)$, if it is left there is a selected $k$ from a
maximal left cell $(m,j)$. For every $A$-zero with $p\ge k$
condition \eqref{eq:goodA} holds, since $p_m$ is the greatest
position of an $A$-witness. Hence $k$ has a continuation with
all interior positions $\le a$ and all interior values $>D$,
by the greedy construction. Its last interior dot $w$ has
$w\le a,\ x_w>Q$ since there is no two-step path from $s$.
If $(m,1)$ is right, a minimal right cell $(i,1)$ supplies the
corresponding ending dot $l$, by reversing both positions and
values. This reversal exchanges $A,B$ and takes $l$ to a starting
dot in a box of the preceding kind. At the other corner $(1,h)$
the two cases are obtained by inversion. In particular a left
cell there supplies a starting dot with a continuation through
positions $>r$ and values $\le Q$, and a right cell supplies
an ending dot with a prefix through positions $\le r$ and
values $>D$ (apart from $s$). All these paths have degree $d_*$.

\Needspace{5\baselineskip}
\paragraph{Bounding $d_*$.}
By reversing both orders if necessary we may work with the
selected starting dot $k\in U_{mj}$ just described at the
first corner. In using this symmetry we keep the chosen paths
and transform their boxes, without reassigning the marks.
In particular $k$ has greatest value in that box.
The restricted split from $k$ to $t$ gives $d_*\le2$.
Suppose $d_*=2$. The first step to $k$ is then external.
Every possible first step to a dot $i$ is external as well.
If $i<k$ or $x_i<x_k$, an internal step could be used off
the path to transport a degree-two path starting through $k$,
by the first-dot operation or its inverse-picture version.
This contradicts induction with smaller $d(x,v)$. A step to a
later and higher dot contains the external one.

Likewise all possible last steps are external. If there is a
selected ending dot $l\in V_0$, use the same argument at that
end. Otherwise the unique selected dot is $k$, and it also has
the continuation given by the other corner, ending through
$w'>a,\ x_{w'}\le Q$. For a possible last dot $u>a$ use its
position to transport the path ending through $w$, and for
$x_u>Q$ use its value to transport the one ending through $w'$.
These alternatives cover the last box since there is no two-step
path.

Thus every step between the first and last interior dots of the
particular path through $k,w$ is internal. Let $u$ be the dot just
after $k$ on this path. Swap $k,u$ to get $y=x(k,u)$ in the ideal.
We show that all new zeros can be put in $A$. For
$k\le p<u$ and $x_k\le b\le D$, the rectangle
$(p_m,p]\times(b,q_m]$ contains no $x$-dot. Values above $D$
are excluded by the witness $(p_m,q_m)$, and among the others
positions after $r$ are excluded by $(c_j,d_j)$. Any remaining
dot would contradict the maximality of $x_k$ in $U_{mj}$. Hence
\[
 f(p,b)\ge f(p_m,b)+f(p,q_m)\ge2.
\]
The first term is positive by the split. A zero at $(p,q_m)$
would be an $A$-witness with $p>p_m$, which is impossible.
So the new zeros all have $p<u\le a$ and $b>D$, as claimed.

The new first and last boxes are contained in the old coordinate
boxes. Every step from $s$ into the new first box is still external.
For an unchanged dot the endpoint dominates the old external
endpoint since the swaps are disjoint. At a moved dot the new
endpoint dominates $x(s,k)$, by the calculation on $s,k,u$.
At the last end the same reasoning uses $x(u,t)$ if a moved dot
lies in the last box, since the original $u$ is then in the old
last box. Thus any path for the new split has at least two
external steps. Induction gives existence and degree at most one,
a contradiction. This proves $d_*\le1$.

\Needspace{5\baselineskip}
\paragraph{Comparing all other paths.}
We first record a useful consequence of the endpoint operations.
If there are two paths of degree $d_*$ with different first
interior dots, both first steps internal, and at least one of
these dots in $U_0$, then every path has degree $d_*$. Indeed
the earlier first position is $\le r$ and the smaller first
value is $\le D$. For a path starting later than that earlier
position, use the earlier step off the path to transport it and
the later of the two given paths. For a greater first value use
the inverse picture. If neither holds, the first dot is in $U_0$
and is weakly below both given dots in both orders. Induction
on the smaller split from it, and a shortcut through it to
one of the given dots, give equality. If it coincides with a
given dot, apply that same induction directly. The assertion
with two internal last steps and one dot in $V_0$ is dual.

If all cells are left, we have one starting dot $k$ with both
continuations. For an internal $s\to k$ contract it on the
first continuation to compare with any path starting later,
and on the second in the inverse picture to compare with any
path starting higher. Earlier and lower starts are handled by
a shortcut as above. For an external $s\to k$ both last steps
from $w,w'$ must be internal. A path ending through a dot of
position $\le a$ can be compared with the path through $w$
by transporting both with the last step at $w'$ off both paths.
For a last value $\le Q$ use the step at $w$ and compare with
the path through $w'$. For a last dot $l\in V_0$ with $x_l>x_w$, insert $l$ into the
step from $w$ to $t$ and apply induction on the smaller split
from $s$ to $l$. For $x_l<x_w$ transport both the given path and
the path through $w'$ using the step at $w$ off both paths. The all-right case follows by reversal.

Finally let both marks occur. If a corner supplies a starting
dot whose first step is external, the continuation given by
that corner and a path from that dot to a selected ending dot
have distinct last dots, one in $V_0$. Both last steps are
internal, so the preceding comparison applies. The analogous
assertion holds for an external last step from a corner ending
dot. We may therefore assume all supplied corner steps internal.
If both corners supply starting dots, they are distinct (a common
one would belong to $U_{mh}$), and we are done. If both supply
ending dots and they are distinct we are likewise done. A common
ending dot lies in $V_{11}$ and has both reversed continuations,
so the all-right argument applies to it.

In the remaining case, after inversion if necessary, the first
corner supplies a starting dot $k\in U_{mj}$ and the second an
ending dot $l\in V_{1j'}$. To compare a path starting later
than $k$, contract $s\to k$ on its particular continuation
through $w$ and transport the given path. To compare one
starting higher than $x_k$ use the same step off both paths in
the inverse picture, comparing with the particular path ending
through $l$. This works because its first interior value exceeds
$D\ge x_k$. An earlier, lower first dot again allows the
shortcut argument. This completes the proof of
Theorem~\ref{thm:grade}. \qed

\Needspace{16\baselineskip}
\begin{example}[Several witnesses in one split]\label{ex:grid}
To illustrate the grid independently of the coloring, take
the entire rectangle from $1$ to $22$ for the permutations
\[
\begin{aligned}
 x&=(1,13,11,15,6,8,9,19,3,21,4,20,2,16,17,5,18,7,12,14,10,22),\\
 v&=(22,12,14,13,18,17,16,15,20,19,21,2,5,4,3,7,6,10,9,8,11,1).
\end{aligned}
\]
The rank count gives $x\le v$ with the split below.
The underlines indicate the retained witnesses.
\[
\begin{aligned}
 A&=\{(2,12),\ \underline{(4,14)},\ \underline{(8,18)},\ (10,20)\},\\
 B&=\{(12,2),\ \underline{(15,5)},\ \underline{(17,7)},\ (20,10)\}.
\end{aligned}
\]
Writing sets of dots by their positions, the two tables are
\[
 (U_{ij})=\begin{pmatrix}
 \{5,6,7\}&\{6,7\}\\
 \varnothing&\varnothing
 \end{pmatrix},
 \qquad
 (V_{ij})=\begin{pmatrix}
 \varnothing&\varnothing\\
 \{14,15\}&\{14,15,17\}
 \end{pmatrix}.
\]
Neither $U_{22}$ nor $V_{11}$ gives a dot. The maximal left
cell $(1,2)$ selects $7$, the minimal right cell $(2,1)$ selects
$14$, and the path $1,7,14,22$ realizes their comparison
(Figure~\ref{fig:witness}).
\end{example}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.278cm,y=.278cm,>=stealth,font=\footnotesize]
  \fill[black!11] (4.5,7.5) rectangle (10.5,10.5);
  \fill[black!11] (12.5,12.5) rectangle (15.5,18.5);
  \draw[step=.278cm,black!12,line width=.18pt] (1,1) grid (22,22);
  \draw[slate,line width=.4pt] (4.5,7.5) rectangle (10.5,10.5);
  \draw[slate,line width=.4pt] (12.5,12.5) rectangle (15.5,18.5);
  \draw[->,slate] (.35,.35)--(23.4,.35) node[right] {$i$};
  \draw[->,slate] (.35,.35)--(.35,23.4) node[above] {$x_i$};
  \foreach \k in {1,4,7,10,13,16,19,22}{
    \draw[slate] (\k,.35)--(\k,.06) node[below,inner sep=1.35pt] {$\k$};
    \draw[slate] (.35,\k)--(.06,\k) node[left,inner sep=1.35pt] {$\k$};}
  \foreach \k/\l in {2/12,10/20,12/2,20/10}
    \node[inner sep=0pt,font=\scriptsize] at (\k+.5,\l+.5) {$\times$};
  \foreach \k/\l in {4/14,8/18,15/5,17/7}
    \node[draw,circle,inner sep=0pt,line width=.38pt,font=\tiny]
      at (\k+.5,\l+.5) {$\times$};
  \foreach \i/\j in {1/1,2/13,3/11,4/15,5/6,6/8,7/9,8/19,9/3,10/21,11/4,
                   12/20,13/2,14/16,15/17,16/5,17/18,18/7,19/12,20/14,21/10,22/22}
    \fill (\i,\j) circle (1.42pt);
  \draw[->,shorten <=2.1pt,shorten >=2.2pt,line width=.8pt] (1,1) to[bend left=36] (7,9);
  \draw[->,shorten <=2.1pt,shorten >=2.2pt,line width=.8pt] (7,9)--(14,16);
  \draw[->,shorten <=2.1pt,shorten >=2.2pt,line width=.8pt] (14,16) to[bend right=12] (22,22);
  \foreach \i/\j in {1/1,7/9,14/16,22/22}\fill (\i,\j) circle (1.95pt);
  \node[left,inner sep=1pt] at (4.5,9) {$U_{12}$};
  \node[right,inner sep=1pt] at (15.5,14.5) {$V_{21}$};
\end{tikzpicture}\hspace{1.7em}%
\begin{minipage}[b]{.38\linewidth}
\small
For $U_{12}$ we require
\[
 4<i\le10,\qquad 7<x_i\le10.
\]
The dots have positions $6,7$. The one of greatest value is $(7,9)$.

\medskip
For $V_{21}$ we require
\[
 12<i\le15,\qquad 12<x_i\le18.
\]
The positions are $14,15$. The dot of least value is $(14,16)$.
\par\vspace{3.1em}
\end{minipage}
\caption{The path in Example~\ref{ex:grid}. Each cross is placed at
$(p+\tfrac12,b+\tfrac12)$ for a cut with zero slack. Circles mark
the four retained witnesses. The shaded boxes select the two interior
dots of the path.}
\label{fig:witness}
\end{figure}

\Needspace{8\baselineskip}
\section{Rank conditions at cuts of zero slack}\label{sec:schur}

The path theorem has the following consequence for the full slice.
It concerns the actual projected equations after elimination.

\begin{theorem}\label{thm:zeros}
For every point of $S_{x,v}$, apply \eqref{eq:dilation} in edge
coordinates and reconstruct the other entries as in
Lemma~\ref{lem:embed}. All the cut rank conditions at which
$r_x(p,b)=r_v(p,b)$ still hold. The result is independent of all
choices of elimination cuts.
\end{theorem}

\begin{proof}
Use dot indices in $N$ as in Lemma~\ref{lem:embed}. For an increasing
pair $s,t$ write $V$ for the dots strictly between them in both
orders. For $K\subseteq V$ set
\[
 F_{st}(K)=N_{ts}-N_{t,K}N_{K,K}^{-1}N_{K,s}.
\]
When a larger set of dots occurs as argument, intersect it first
with $V$. Only these dots can occur in the path expansion. At a
zero $c=(p,b)$ of the pair's rectangle put
\[
 K_c=\{i\in V:i\le p,\ x_i>b\},\qquad
 U_c=\{i\in V:i>p,\ x_i\le b\}.
\]
The equations at zero cuts are precisely $F_{st}(K_c)=0$ for all
such pairs and cuts, by taking the Schur complement of the full
unit triangular pivot submatrix. We prove that they still hold
after scaling by induction on $t-s$.

First, in the reconstructed matrix,
\begin{equation}\label{eq:window}
 F_{st}(K)=F_{st}(K_c)\qquad
       (K_c\subseteq K\subseteq V\setminus U_c).
\end{equation}
Indeed, eliminate $K_c$ first. In the expansion over further dots
of $K$, any nonconstant route through such dots must have a step
from $i\le p,\ x_i\le b$ to $j>p,\ x_j>b$, since no remaining dot
is of either other type. This step is on a shorter interval and its
entry is zero by induction at $c$. This proves \eqref{eq:window}
using the associativity of Schur complements.
The same formula holds for the original point.

Comparable zeros in the product order on $(p,b)$ give the same
value in \eqref{eq:window} by taking the union of their two $K_c$'s,
which is disjoint from both $U_c$'s. The connected components under
comparability are strictly ordered in increasing first coordinate
and decreasing second coordinate. In fact a point incomparable
with both ends of a comparable pair lies strictly on the same side
of both, and one can then follow a chain of such pairs. Thus for
each two consecutive components there is a split $A,B$ between
them as in \eqref{eq:split}.

Fix this split and put
\[
 K_-=\bigcup_{c\in A}K_c,\qquad
 K_+= V\setminus\bigcup_{c\in B} U_c.
\]
We have $K_-\subset K_+$, with difference precisely the admissible
interior dots. The value at $K_-$ represents the last component
of $A$, using a zero in $A$ of greatest first coordinate in
\eqref{eq:window}. The value at $K_+$ likewise represents the
first component of $B$.

On the admissible dots including $s,t$, let $R$ be the matrix
after eliminating $K_-$, and set $J=R^{-1}$. Thus for increasing
pairs $i,j$ of these dots,
\[
 R_{ji}=F_{ij}(K_-),\qquad J_{ji}=-F_{ij}(K_+).
\]
The second equality follows by eliminating all intermediate
admissible dots or by the triangular inverse formula. For every
proper subpair the following statements hold.
\begin{enumerate}
\item If the pair rectangle contains a zero of $A$, then $R_{ji}=0$.
\item If it contains a zero of $B$, then $J_{ji}=0$.
\item For an edge we have $R_{ji}=X_{ij}$, using the edge entry
of the matrix under consideration.
\end{enumerate}
For the first statement an $A$-zero contributing a dot of $K_-$
strictly between $i,j$ must itself be in the pair rectangle by
admissibility of the endpoints. Apply \eqref{eq:window} for the
greatest first coordinate among these zeros in the rectangle and
use induction. The argument applies even if no such dot occurs,
by choosing among all $A$-zeros in the rectangle. The second
statement is dual using the $U_c$ of $B$ and the least first
coordinate. The third follows since an edge rectangle has no zero.

It follows recursively from $RJ=1$ that on all proper subpairs
both entries are linear combinations of products on admissible
edge paths. Indeed on a nonedge where the $R$ entry is not already
set to zero the $J$ entry is zero, determining $R$ by strictly
shorter pairs. Otherwise $R$ is known and determines $J$. These
recursions use the same choices for both matrices. Consequently
\[
 F_{st}(K_-)-F_{st}(K_+)
      =R_{ts}+J_{ts}
      =-\sum_{i\text{ interior admissible}}R_{ti}J_{is}
\]
is given by the same linear combination of path products before
and after scaling. By Theorem~\ref{thm:grade} its value is multiplied
by a single power of the scaling parameter. It was zero at the
original point, and so remains zero. This identifies all consecutive
component values. One of the values is zero by the chosen
elimination, which proves the induction and also uniqueness.
\end{proof}
\Needspace{10\baselineskip}
\begin{example}[Successive comparisons]\label{ex:threecuts}
Let
\[
                 x=154326,\qquad z=365412,\qquad v=563412.
\]
The only nonmaximal bounds of $v$ are $0,2,4$ at $(1,5),(3,3),(5,1)$
respectively. At each of these cuts $x$ attains the bound. The extra
condition for $z$ is simply that the first value be at most three,
as follows from the rank matrices. At each $a\in[x,z]$ the first
three positions therefore have exactly two values above three,
at positions $2,3$. To check a diamond with two internal edges
at $a$, disjoint swaps commute and keep the first value low.
For intersecting swaps only their three positions are involved in
any completion. If these include position $1$, one internal swap
is $(1,k)$ with $k>3$ and $a_k\le3$. The other cannot meet
positions $2,3$. Indeed swapping one of them with $1$ would be
external, and swapping it with $k$ would be downward. Thus
positions $2,3$ stay high, and the bound at $(3,3)$ forces the
first value still to be low. This proves diamond closure.

External edges at $a$ exchange the first position with $2$ or $3$,
excluding a target of value six. If both exist and are incomparable,
the three values have order $132$ and the last two are $5,4$.
Their unique square has top with first three entries $5,4,a_1$ in
that order, still satisfying all three bounds. This verifies the
decomposition.

At $x$ the external entries are $X_{12},X_{13}$. The only increasing
pair omitted from the chart is $(1,6)$. The three cut equations say
\[
 X_{16}=0,\qquad X_{16}=X_{12}X_{26}+X_{13}X_{36},\qquad
 X_{16}=\sum_{i=2}^5 X_{1i}X_{i6}.
\]
After setting $X_{16}=0$, the last equation has terms of two different
external degrees. Comparing consecutive expressions gives two
homogeneous equations instead,
\[
     X_{12}X_{26}+X_{13}X_{36}=0,\qquad
     X_{14}X_{46}+X_{15}X_{56}=0.
\]
The first split allows just the paths through $2,3$, of degree one.
The second allows just those through $4,5$, of degree zero.
No assignment of numbers to the six dots has differences equal to
all eight edge colors, since the path sums from $1$ to $6$ differ.
\end{example}
\Needspace{8\baselineskip}
\section{The obstruction from kernel to cokernel}\label{sec:square}

From now on we prove $\mathcal D$ over $\CC$. The preceding
sections handle all the rank equations with zero slack.
For the others we work at the generic point and exploit the
possibility of deleting a position.

Form a directed graph on the $n$ positions, using $i\to j$ for each
$(i,j)\in E$, regardless of its color. Call the vertices with no incoming
edges sources and the ones with no outgoing edges sinks. Let $M$ be a
generic matrix in $S_{x,v}$, and let $\dot M$ be the velocity obtained
by differentiating \eqref{eq:dilation} at $s=1$, using the polynomials
of Lemma~\ref{lem:embed} for the omitted entries. In other words, take
the derivative of each entry as a polynomial under
$(X_C,X_H)\mapsto(X_C,sX_H)$. Write $A_{p,b}$ for the submatrix of $M$
on the rows $>b$ and columns $\le p$, and $\dot A_{p,b}$ for the
corresponding submatrix of $\dot M$. We say a cut fails if the map
\begin{equation}\label{eq:obstruction}
  \ker A_{p,b}\longrightarrow\operatorname{coker} A_{p,b},
  \qquad a\longmapsto [\dot A_{p,b}a]
\end{equation}
is nonzero. All generic calculations can be made in the function
field of the irreducible variety $S_{x,v}$.

\begin{theorem}\label{thm:square}
Suppose $n$ is smallest among failures of $\mathcal D$, and take a
failure $x,z,v$ in this rank.
\begin{enumerate}
\item The graph has no isolated vertices. There is a failing cut, and
for every failing cut $(p,b)$ all sources are in
$\{i:i\le p,\ x_i\le b\}$ and all sinks in
$\{j:j>p,\ x_j>b\}$.
\item If there are at least two sources, every failing cut satisfies
$p-r_v(p,b)=1$. If there are at least two sinks, every failing cut
satisfies $n-b-r_v(p,b)=1$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{lem:deletion}
For a source or sink $i$, delete position $i$ and value $x_i$,
renumbering the remaining positions and values in order. Projection
deleting column $i$ and row $x_i$ maps $S_{x,v}$ onto a Schubert
slice in $n-1$ letters. The fixed-dot subinterval of the original
interval gives this new interval after renumbering. The same operation
on the ideal gives a hypercube decomposition with the inherited
edge colors.
\end{lemma}

\begin{proof}
For a source the row $x_i$ of $M$ is the $i$-th unit row, since no
nonconstant path can end at $i$. For a sink column $i$ is the
$x_i$-th unit column. In the source case send $t_{x_i}$ to infinity
with other torus parameters one, and in the sink case send it to zero.
The resulting morphism sets every incident entry off the pivot to
zero and leaves all others unchanged. It is a retraction onto the
closed subset with both the row and column unit vectors. This subset
is irreducible since the original slice is irreducible.

On this subset deletion identifies the ranks with the ranks in the
smaller chart plus the fixed pivot contribution at the cuts containing
it. Thus the image is the union of the smaller slices with tops obtained
from permutations $w\in[x,v]$ satisfying $w_i=x_i$. Indeed the order
on permutations with that fixed dot is exactly the smaller Bruhat order,
as follows by inserting the pivot in the rank matrices. The union is
finite and closed, so irreducibility gives a single largest slice.
The open Richardson stratum of each top is nonempty, hence that top
lies below the largest one in the smaller order. This also proves
the assertion about the interval. The same retraction applies to
$S_{x,z}$ since it is contained in $S_{x,v}$.

Diamonds on the remaining positions lift to diamonds on the full set.
Likewise any external antichain in the smaller graph lifts to one in
the original graph. Its cube fixes the deleted dot throughout, by the
word description in Lemma~\ref{lem:word}. Uniqueness is inherited,
which proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
If there were an isolated vertex, the above deletion would be an
isomorphism in the edge coordinates and the result in smaller rank
would imply $\mathcal D$. So there are no such vertices.

At a generic point the ranks are exactly $r_v(p,b)$. The tangent
condition for a fixed rank at a matrix of that rank is the vanishing
of \eqref{eq:obstruction}, as one sees by reducing an invertible
minor to the identity. For the simultaneous conditions, one may see
sufficiency directly in the full matrix chart. Write $M=L v R$ with
$L,R$ upper triangular invertible, using the permutation matrix for
$v$. All the kernel-to-cokernel conditions are preserved by the
corresponding changes of bases. At $v$, the entries of
$L^{-1}\dot M R^{-1}$ forced to be zero are precisely the entries
$(j,i)$ with $j>v_i$ and $v^{-1}(j)>i$. Each such entry is detected
at the cut $(i,j-1)$. All other elementary variations are produced by
left or right upper triangular operations. This is the tangent space
to the upper triangular double coset. Intersecting with the echelon
chart gives the tangent condition there, since the opposite cell
and the Schubert cell are transverse. Equivalently their tangent
spaces in the flag variety are the images of the two opposite
triangular Lie algebras, whose sum is the full matrix algebra.

If no cut failed, the Euler derivation
$D=\sum_{h\in H}X_h\partial_{X_h}$ would be tangent at the generic
point of the embedded slice. For each polynomial $f$ in the vanishing
ideal, $Df$ would then belong to that ideal. Interpolation in $D$ on
the finitely many homogeneous degrees of $f$ would put every
homogeneous part in the ideal, proving $\mathcal D$. Hence some cut
fails.

Fix a failing cut and set $A=A_{p,b}$, $K=\ker A$ and
$Q=\operatorname{coker} A$. Denote \eqref{eq:obstruction} by $B$.
For every source $i$, the matrix and velocity after deleting the
source satisfy the tangent conditions in the smaller chart. Indeed
Lemma~\ref{lem:deletion} and minimality give the dilation there.
The omitted entries outside the deleted row and column are
polynomials in the surviving variables alone since a path cannot use
a source as an interior vertex. These polynomials agree with the
smaller reconstruction on the whole projected slice, by surjectivity
in Lemma~\ref{lem:deletion}. In smaller rank the dilated point stays
in that slice. Differentiating there proves the equality of velocities
even if different elimination cuts are chosen.

If $i>p$, its column is absent and its row, when present, is zero in
both matrices at the cut. If $i\le p$ and $x_i>b$, the unit row
forces every kernel vector to have $a_i=0$, and the pivot can be
removed. In both cases tangency after deletion would force $B=0$.
Thus $i\le p$ and $x_i\le b$. In this case deletion just removes
column $i$ from $A$. In particular
\[
       a\in K,\quad a_i=0\qquad\Longrightarrow\qquad B(a)=0.
\]
Here the image of the smaller matrix is contained in that of $A$.
It follows that $B$ has rank one, and each source functional
$a\mapsto a_i$ on $K$ is nonzero and proportional to the same
linear form. The transpose argument for sinks gives the location
asserted in part 1, with nonzero proportional evaluations of the
sink rows on the left kernel $\ker A^{\mathsf T}$.

We give a variation argument for these proportionality statements.
If $a\ne0$ is a kernel vector whose coordinates at all sources vanish,
let $m$ be its first nonzero position. Then $(Ma)_{x_m}=a_m$ by the
echelon form, taking $a$ to be zero after position $p$. Choose a
source $i$ with a directed path to $m$. Hence $i<m$ and $x_i<x_m$.
Add $u$ times row $x_m$ to row $x_i$ and return to echelon form
using upper triangular column operations followed by upper triangular
row operations. Concretely, factor the new dot-indexed matrix as
unit lower triangular times upper triangular, which is possible
since all leading principal minors are one at $u=0$. Cancel the
second factor on the right. Clear entries above the pivots in
value order by row operations, working through the columns from
last to first. Each pivot row used is zero to the right of its
pivot, so these operations preserve the unit lower triangular form. These operations are defined on a neighborhood of
$u=0$ and give another point of the slice. To track the kernel write
$N_{ji}=M_{x_j,i}$ as before. The upper triangular column multiplier
has first derivative at zero equal to the negative of the upper
triangular part, including the diagonal, of
\[
                      N^{-1}E_{im}N.
\]
Indeed the column reduction makes the dot-indexed matrix unit lower
triangular. The subsequent row reduction clears the entries above
the pivot in value order, using only upper triangular row operations.
Such operations preserve the kernel at every cut. Consequently
transporting $a$ by the inverse column multiplier gives a kernel
vector whose $i$-th entry has derivative $a_m$, since row $i$ of
$N^{-1}$ is the $i$-th unit row and the entries of $a$ before $m$
vanish. Its entries at all other sources have derivative zero by the
same unit-row property. All generic rank and kernel identities
remain valid in this family over the rational function field in $u$.
Indeed the change specializes at zero to the original generic
point so the family is still generic, and the change of basis
transports an entire kernel basis.

If there are at least two sources and $\dim K>1$, there exists such
an $a$ by proportionality. Choose another source $i'\ne i$, and a
second vector in $K$ with nonzero $i'$-entry. The determinant of the
two source evaluations on the two transported vectors must vanish.
Its derivative is nonzero, a contradiction. This proves the kernel
dimension assertion for multiple sources.

For the corresponding left-kernel arguments use the matrix
$w_0 M^{\mathsf T}w_0$, where $w_0$ reverses the coordinates.
It is in the same type of chart with permutations transformed by
$w\mapsto w_0 w^{-1}w_0$, and interchanges sources and sinks.
The cuts are transposed and reversed, preserving inclusion of
submatrices. The preceding dimension argument gives $\dim Q=1$
at any failure with at least two sinks. Transposition and reversal
carry edge coordinates and their colors to their counterparts.
Elimination cuts may be transported as well, or one can simply
use the choice independence in Theorem~\ref{thm:zeros}.
\end{proof}
\Needspace{5\baselineskip}
\subsection{Where a failure can occur in the top permutation}

A skew cut of $v$ is a position $p$ with
$1\le p<n$ and $\min_{i\le p}v_i>\max_{i>p}v_i$.
Cutting at all these positions gives its skew blocks. Each is a
consecutive string of positions with a consecutive set of values.

\begin{proposition}\label{prop:skew}
In the setting of Theorem~\ref{thm:square}, put
\[
 l_p=\min_{i\le p}v_i,\qquad h_p=\max_{i>p}v_i,\qquad
 \Omega=\{(p,b): 1\le p<n,\ l_p\le b<h_p\}.
\]
The failing cuts are a union of whole connected components of
$\Omega$, using horizontal and vertical adjacency. These components
correspond to skew blocks of length at least two.
\begin{enumerate}
\item If there are at least two sources, each failing block on the
values $L,\ldots,H$ has the form $(L,H,H-1,\ldots,L+1)$.
\item If there are at least two sinks, the form is
$(H-1,H-2,\ldots,L,H)$.
\item If both multiplicities occur the block has length two.
\end{enumerate}
\end{proposition}

\begin{proof}
Both kernel and cokernel are nonzero precisely on $\Omega$.
The nonempty rows of $\Omega$ are intervals, with both endpoints
weakly decreasing in $p$. Two consecutive nonempty rows overlap.
Indeed, if $l_p\ge h_{p+1}$ then $h_p>l_p$ forces
$v_{p+1}>l_p$, so $l_{p+1}=l_p\ge h_{p+1}$, a contradiction.
Empty rows are exactly the skew cuts. This proves the assertion
about connected components.

Use the following two evaluations at each cut in $\Omega$. On
$\ker A_{p,b}$ use $a\mapsto a_1$, and on the left kernel use
$\lambda\mapsto\lambda_n$, indexing by original row names. The first
dot and the dot of value $n$ are a source and a sink respectively.
By the deletion argument of Theorem~\ref{thm:square}, the pairing
$\lambda^{\mathsf T}\dot A_{p,b}a$ is a scalar multiple of
$a_1\lambda_n$, and at a failure both evaluations are nonzero as
functionals. We will only compare scalars where both evaluations are
nonzero, so the scalar is then unique.

In the case of just one source, it is both the first dot and the
dot of value one. Then $a\mapsto a_1$ is nonzero at every cut in
$\Omega$. If it vanished on the kernel, take any nonzero vector in
that kernel. The variation in Theorem~\ref{thm:square} applied to
its first nonzero coordinate produces a kernel vector with nonzero
first coordinate, a contradiction. The dual assertion holds for the
last row if there is just one sink. If there are
several sources and a cut fails, its kernel has dimension one.
At any adjacent cut in $\Omega$ the first evaluation is still
nonzero. On adjoining a column or deleting a row the kernel
contains the old kernel (with zero extension for an added column).
On deleting a column or adjoining a row it is contained in the
old one and is nonzero, thus still the same line under this
identification. The same argument works on the left kernel
when there are several sinks.

Consequently both evaluations are nonzero at every neighbor in
$\Omega$ of a failure. The scalar agrees across that edge.
At fixed $p$ take $a$ in the kernel for the larger set of rows
and extend a left-kernel vector from the smaller set by zero.
At fixed $b$ extend a kernel vector by zero from the smaller set
of columns and take a left-kernel vector for the larger set.
In both cases the evaluations can be chosen nonzero, and the
two pairings coincide. This proves the propagation assertion.

For multiple sources, a failing component therefore has
$p-r_v(p,b)=1$ throughout. Let the corresponding block start at
position $s$ and end at $t$. For $s\le p<t$, set $b=h_p-1$.
Exactly one entry of the prefix through $p$ is less than $h_p$.
In particular $v_s<H$, and $H$ must occur at $s+1$, since otherwise
the first two entries of the block would both be smaller than $H$.
More generally $v_s$ must be the minimum $L$. If a smaller entry
occurred at $k>s$, then either there would be a later entry larger
than $v_s$, giving two prefix entries below $h_k$, or there would
be a last entry larger than $v_s$ before $k$. In the latter case,
let $j$ be the last such entry. No smaller entry than $v_s$ can
occur before $j$, by the same two-entry argument, and so the cut
after $j$ is a skew cut inside the block. This is impossible.
With $v_s=L$, an increasing pair in the remainder of the block would
again give two prefix entries below the corresponding suffix maximum.
This proves the stated form. The form for multiple sinks follows by
reverse transpose.

The two forms agree only for a two-element block.
\end{proof}
\Needspace{8\baselineskip}
\section{Rank conditions between two groups of zeros}\label{sec:middle}

Here is a criterion for a positive-slack rank bound which follows
from Theorem~\ref{thm:grade}. In this section we need only zeros
belonging to $\Omega$ of Proposition~\ref{prop:skew}. A zero outside
$\Omega$ is in no increasing-pair rectangle, since such a pair
forces both a low prefix dot and a high suffix dot at the cut.

Fix $(P,B)\in\Omega$ in a component without zeros. The zeros in $\Omega$ fall into the two groups defined by
\[
 \mathcal A=\{(p,b):p<P,\ b>B\},\qquad
 \mathcal B=\{(p,b):p>P,\ b<B\},
\]
where only the zeros in $\Omega$ are included in the two sets.
This follows from the description by skew blocks. Partition the
dots using the cut as follows.
\[
 \begin{array}{c|cc}
              & i\le P & i>P\\ \hline
 x_i>B       & K & V\\
 x_i\le B    & U & L
 \end{array}
\]
The submatrix at the cut has columns $U\cup K$ and rows $K\cup V$
in dot indices. Pivoting on $K$ will leave a matrix with columns
$U$ (inputs) and rows $V$ (outputs). Dots of $L$ may still occur in
expressions for its entries through the reconstruction of omitted
coordinates.
Discard each dot in either of the sets
\[
 K_- =\bigcup_{(p,b)\in\mathcal A}\{i\le p:x_i>b\},\qquad
 L_- =\bigcup_{(p,b)\in\mathcal B}\{i>p:x_i\le b\}.
\]
Thus $K_-\subseteq K$, $L_-\subseteq L$, and every dot of
$U\cup V$ remains.
On the remaining dots use the edges in $E$, with their original
directions and colors. Let $G$ be the subgraph on the dots lying
on directed paths from $U$ to $V$.

\begin{lemma}\label{lem:middle}
If there are numbers $b_i$ on $G$ with
$b_j-b_i=\mathbf 1_{\{(i,j)\in H\}}$ on every edge of $G$, the
rank at $(P,B)$ is preserved by dilation and reconstruction on
$S_{x,v}$.
\end{lemma}

\begin{proof}
Use $N$ in dot indices. Eliminate $K_-$ and then omit $L_-$,
calling the resulting matrix $R$. For a remaining increasing pair
$i,j$ its entry is $F_{ij}(K_-)$, and the corresponding entry of
$R^{-1}$ is $-F_{ij}(K_+)$ where $K_+$ is the complement of $L_-$.
The argument with~\eqref{eq:window} in the proof of
Theorem~\ref{thm:zeros} applies to every such pair, since all
zero equations now hold in both matrices. In particular $R_{ji}=0$
if the pair sees an $\mathcal A$-zero, $(R^{-1})_{ji}=0$ if it
sees a $\mathcal B$-zero, and $R_{ji}=X_{ij}$ on edges. It follows
by the same triangular recursion that the entries of $R$ off the
diagonal are sums with signs of products on paths of remaining
edges, with identical formulas before and after scaling.

Eliminate $K\setminus K_-$ next. The rank at the cut is $|K|$
plus the rank of the residual matrix on rows $V$ and columns $U$.
Its entry at $j,i$ is a sum with signs of products on paths
from $i$ to $j$ in $G$ by the Schur complement formula. It is
therefore multiplied by $s^{b_j-b_i}$ under dilation, whenever
there is such a path, and is zero otherwise. We can use integral
potentials by subtracting a base value in each component.
This gives diagonal row and column scalings, as required.
\end{proof}

\begin{proposition}\label{prop:endpoints}
In a counterexample to $\mathcal D$ of smallest $n$ and then
smallest $d(x,v)$ there must be at least two sources or at least
two sinks.
\end{proposition}

\begin{proof}
Assume there is only one of each. Then $x_1=1$ and $x_n=n$.
Proposition~\ref{prop:raise} implies that $v$ has both right and
left ascents at the first and last simple generators. In particular
$v_1<n$ and $v_n>1$. Hence $(1,n-1)$ and $(n-1,1)$ are both zeros
in $\Omega$. If the permutations coincide the conclusion is
immediate, so assume $n\ge 2$.

A failing component of $\Omega$ has no zero, by
Theorem~\ref{thm:zeros} and Proposition~\ref{prop:skew}. At any of
its cuts $(P,B)$, the two indicated zeros thus belong respectively
to $\mathcal A$ and $\mathcal B$. These sets give a split in the
full rectangle from dot $1$ to dot $n$ and the dots retained in
Lemma~\ref{lem:middle} are exactly its admissible dots.
Every dot in $U$ is reachable from $1$ by a path entirely in $U$,
by following incoming edges backwards until reaching a source.
Likewise every dot in $V$ can reach $n$ inside $V$. Thus every
path in $G$ extends to an admissible path from $1$ to $n$.
All the latter paths have the same degree by
Theorem~\ref{thm:grade}. Assign each dot in $G$ the degree
of a path to it from $1$, which is well defined by appending
a fixed continuation to $n$. This gives the potentials of
Lemma~\ref{lem:middle}, a contradiction.
\end{proof}
\Needspace{8\baselineskip}
\section{Paths across a rectangular rank bound}\label{sec:frozen}

We treat a block of the multiple-source form of
Proposition~\ref{prop:skew}. Let $P+B+\rho=n$ with $\rho\ge0$,
put $H_0=B+\rho+1$, and suppose
\[
 \begin{gathered}
 v=(v_1,\ldots,v_{P-1},B,H_0,H_0-1,\ldots,B+1,
                       v_{P+\rho+2},\ldots,v_n),\\
 \{v_1,\ldots,v_{P-1}\}=\{H_0+1,\ldots,n\}.
 \end{gathered}
\]
Let $v^+$ replace the block $B,H_0,\ldots,B+1$ by
$H_0,H_0-1,\ldots,B$. Its ranks are maximal except possibly
at $p<P,\ b\ge H_0$ or $p\ge P+\rho+1,\ b<B$, where the
ranks are the same as for $v$. To be below $v$ is equivalent
to being below $v^+$ with rank at most $P-1$ at $(P,B)$.
Indeed at every cut of the component of $(P,B)$ the bound
is $p-1$, implied by that one bound, and all other bounds
are unchanged.

Keep the notation of Section~\ref{sec:middle} and suppose
$m=|U|\ge2$. Then
$|V|=m+\rho$ and $f(P,B)=m-1$. Every other cut of this
component has at least this much slack, since it has
$p\ge P$ and $b\ge B$ and thus at least $m$ low prefix
dots. In this section a path has
endpoints $s\in U,t\in V$ and uses the edges of $G$. The only
zeros inside its endpoint rectangle are from $\mathcal A$ and
$\mathcal B$.

Call such a path regular if it satisfies the following condition.
When the rectangle contains zeros only of $\mathcal A$ and at
least one of these, the path must avoid $L$. When it contains
zeros only of $\mathcal B$ and at least one of these, it must
avoid $K$. There is no restriction in the other two cases.

\begin{theorem}\label{thm:isolatedpaths}
A regular path has degree at most one. When there is a regular
path, all paths in $G$ with the same endpoints have that same degree.
\end{theorem}

For a pair with zeros of both types this follows from
Theorem~\ref{thm:grade}. Indeed the remaining dots in the pair
rectangle meet precisely the requirements of the restricted split.
For instance an $\mathcal A$-zero excluding a dot in that rectangle
is itself in the rectangle, since the dot is earlier and higher
than the cut and $p<P<t$, $b>B\ge x_s$. The case with no zeros
follows by shortcuts. Inversion exchanges the two remaining cases.
We give the proof for $\mathcal A$.

The idea is to arrange a contradiction of the same kind as in
Lemma~\ref{lem:one}. There the whole forward word was forbidden
and every proper subword was allowed. Here the forward word is
itself allowed. We will complete a segment of it on disjoint
positions so that precisely the full product breaks the central
rank bound. Theorem~\ref{thm:external} will give the additional
letters needed for the cube argument.

\Needspace{5\baselineskip}
\subsection{Completing the unused positions}

With only $\mathcal A$-zeros, on a path of increasing dots the
forward product of the consecutive swaps is at most $v$, as is
every subword. In fact, on any consecutive run of selected steps,
at a prefix ending at $p$ within the run the rank increment is
one from the initial value of the run up to, but excluding, the
value of the first dot of the run after $p$. It is zero elsewhere.
An $\mathcal A$-zero cannot meet this increment, by admissibility
and the edge condition. The assertion about the rank increment
also shows that for any two successive steps without a shortcut
there is a zero
\begin{equation}\label{eq:blockers}
 d_{a-1}\le p_a<d_a,\qquad x_{d_a}\le b_a<x_{d_{a+1}}
\end{equation}
for the three consecutive dots $d_{a-1},d_a,d_{a+1}$. Indeed the
missing shortcut has a zero in its rectangle, and only this part
remains possible by admissibility and the step rectangles.

\begin{lemma}\label{lem:completion}
Let $D=(d_0,\ldots,d_h)$ be a segment of this path from a dot
of $U$ through dots of $K$ only to a dot of $V$, with no shortcuts.
Choose $\rho$ dots of $V$ outside $D$ to stay unchanged.
The full forward product on $D$ can be completed on the
remaining free positions to a permutation $w\le v^+$ with
rank $P$ at $(P,B)$. On the free positions the completion is
the least one above their original order having full rank there. With that completion
fixed, omitting any step on $D$ gives a permutation $\le v$.
The same holds with the full product on $D$ and any strictly
smaller completion above the original order.
\end{lemma}

\begin{proof}
Call the positions in $D$ and the $\rho$ unchanged positions
fixed. All others are free. After the
forward product on the fixed positions the prefix entries there
are $x_{d_1},\ldots,x_{d_h}$ in order, and $d_h$ carries
$x_{d_0}$. Thus on the free positions the number of high values
(those above $B$) equals the number of prefix positions. There
is a least permutation above the original order of the free
dots putting all those high values in the free prefix. To see
this, scan the free prefix in order, retaining each high value
if still unused and otherwise taking the least unused high value.
At every stage the chosen set consists of the high values
originally present so far, filled to size with the smallest
remaining high values. Use the reversed operation, reversing
values as well, on the free suffix. At each cut the rank on
the free dots is the maximum of the original free rank and the
least rank forced by separation of the two groups of values.
In fact on a free prefix of size $a$ and a threshold $b\ge B$
the number above $b$ is the larger of the original number there
and $a$ minus the number of free values in $(B,b]$. For $b<B$
the rank is $a$. The suffix calculation follows by reversing
positions and values. This proves both domination and minimality.
In particular inversion takes this least completion to the least
completion for the exchanged cut, since it preserves the order
and the separation condition.

We check the forced ranks after restoring the fixed dots. The
original free ranks combined with the fixed product already
satisfy the bounds for $v$. At $p<P$, $b\ge H_0$, the additional requirement is
\begin{equation}\label{eq:quota}
 \#\{\text{fixed positions after }p\text{ with new value in }(B,b]\}
 \ \le\ \#\{r>p:B<v^+_r\le b\}.
\end{equation}
Indeed the fixed dots counted on the left remove that many
small high values from those available for the first $p$
positions. More explicitly the forced bound from total
availability on the free positions, after adding fixed
contributions, is $p-(b-B)$ plus the left side of~\eqref{eq:quota}.
The bound $r_{v^+}(p,b)$ is $p-(b-B)$ plus the right side.

The right side already counts $B+1,\ldots,H_0$, enough
for the $\rho$ unchanged positions and one more position.
The indices $0\le k<h$ for which $d_k>p$ and
$x_{d_{k+1}}\le b$ are consecutive.
After the first such index, for every subsequent $k$ the zero in
\eqref{eq:blockers} has $p_k\ge d_{k-1}>p$ and
$b_k<x_{d_{k+1}}\le b$. The value $x_{d_{k+1}}$ occurs after
$p_k$ in $x$. By $f(p_k,b_k)=0$ and
$f(p_k,x_{d_{k+1}})\ge0$, there is a value of $v$ after $p_k$
in $(b_k,x_{d_{k+1}}]$. These intervals are disjoint and all
their values exceed $H_0$ since $b_k\ge H_0$.
They give the other required entries of $v^+$.

At $p\ge P+\rho+1$, $b<B$, use the inverse picture, interchanging
positions and values. The inverse of $v$ has the same block
form with $P$ and $B$ interchanged. In addition to the $\rho$
unchanged dots there is only one fixed suffix position $d_h$
in the original picture, and hence only one further fixed
high value in the inverse picture. The $\rho+1$ guaranteed
entries suffice. The other cuts have the largest possible
rank bound in $v^+$. This proves the completion claim. Any proper subword on $D$ has zero
increment at $(P,B)$, since only a run from $d_0$ to $d_h$
can raise that rank. A strictly smaller free completion
cannot have full rank by minimality. This proves the last
assertions.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Bounding the path degree}

Suppose there is a regular path of degree at least two, and
choose a counterexample with $d(x,v)$ minimal. Use inversion
if necessary to have only $\mathcal A$-zeros. Remove shortcuts
and trim internal first or last steps between two dots of $U$
or two dots of $V$. The path still has at least two external
steps, so cannot have lost all zeros. Since all increasing
pairs within $U$, or within $V$, are edges, what remains is
a segment $D$ as in Lemma~\ref{lem:completion}, possibly
preceded by one external step within $U$ and possibly followed
by one external step within $V$. Call these the extra steps.

Choose the $\rho$ unchanged output dots away from the extra
terminal step if there is one. This is possible since $m\ge2$.
Take the least free completion in that lemma, writing $x_F,w_F$
for the original and completed free permutations, standardized
on the free positions. We have $x_F<w_F$, since $m-1\ge1$
free input dots remain. All the transpositions $e$ on free
positions with $x_F\to x_Fe\le w_F$ give edges at $x$.
We claim that every one is external.

Suppose one of them is internal and pass to $y=xe$. The full
product on $D$ together with $e$ is below $v^+$. In particular
every individual step of $D$ together with $e$ is below $v$
if $D$ has at least two steps. This also holds for $h=1$
unless $m=2$ and $e$ exchanges a free input and a free output.
In that exceptional case at least one extra step must be present.
An exchange of the sole free input and sole free output would
contain any extra step, so cannot be internal.

Thus each step on $D$ keeps its color at $y$, by a commuting
diamond. Its interior dots remain admissible. Indeed a new
$\mathcal A$-zero with position at or after such a dot and
value below it would violate the rank increment for the
forward product on $D$, since this zero is before $P$.
No $\mathcal B$-zero can exclude a $K$-dot.

Each extra step also survives, possibly with a changed endpoint.
For clarity consider an initial external step $s\to d_0$.
If the swap does not move $s$, use the same step. If the new
value at $s$ is still below $x_{d_0}$ use the same positions
as well. If it is higher, the swap must have moved the old
value of $s$ to a position $s'<d_0$, since an internal
rectangle cannot contain the external one. Use $s'\to d_0$.
All these steps are available since they are within the new
input set. They remain external by domination of the original
external endpoint or the triangle rule. More explicitly, the
only case with the same positions where one needs the triangle
rule is a swap $(s,k)$ with $s<k<d_0$ and
$x_k<x_{d_0}$. Then $(k,d_0)$ was external and the new
endpoint dominates it. In the changed-position case the new
endpoint dominates the old one by the three-position comparison.
The terminal case uses the same three-position comparisons
with both orders reversed and interchanged. Here we use only
that all increasing pairs within the new output set are available.
Thus if the former last value moves below the preceding value,
we follow it to its new position, which is still after the
preceding dot. Otherwise we retain the terminal position.

If the new input count is at least two, the transported path
still gives a contradiction. Indeed, if it gains a
$\mathcal B$-zero and retains an $\mathcal A$-zero, use
Theorem~\ref{thm:grade}. It cannot lose all its
$\mathcal A$-zeros while gaining a $\mathcal B$-zero because
the former requires changing the starting position or final
value, and each such change uses a swap entirely before or at
$P$ or entirely above $B$, respectively, preserving the starting
value and final position and leaving the $\mathcal B$ region
unchanged. If no zero remains use shortcuts, and otherwise use
minimality. If the new input count is one, no extra step is
present, since a swap removing the only free input or only
free output would contain the extra step. The new central
zero then gives a split with the retained $\mathcal A$-zeros
on one side and all zeros of the central component together
with the $\mathcal B$-zeros on the other. Indeed all zeros
of this component have position at least $P$ and second
coordinate at most $H_0-1$. The interior $K$-dots are admissible for this
split. Again Theorem~\ref{thm:grade} is a contradiction.
This proves the claim.

We now use Theorem~\ref{thm:external}. Take a point of
$S_{x_F,w_F}$ in the cell of $w_F$, restoring the fixed
positions as unit columns and rows of $x$. This gives a point
of $S_{x,v}$ by Lemma~\ref{lem:completion}, since the ranks
add. Its edge support is entirely external. In fact it uses
only free positions and any nonzero entry in the free chart
that is not an edge there is a sum of path products in free
edges there. If the pair is an edge in the large chart, a
nonempty such product would force the pair to be external
by the triangle rule. Consequently some antichain $T$ of
external transpositions on free positions has cube top equal
to the free completion, with the fixed dots unchanged.
By Lemma~\ref{lem:word}, an ordered product on $T$ realizes
this permutation and every proper subword gives a strictly
smaller free permutation.

Concatenate the forward word on $D$ and the ordered word
on $T$. Every proper subword is below $v$, by
Lemma~\ref{lem:completion}, and the full product is not.
There are at least two external letters. Otherwise the
nonempty $T$ would be a singleton and $D$ entirely internal,
so both extra steps would be present. A single free swap
completing the rank forces $m=2$ and exchanges the extra
endpoints, contradicting the missing shortcut between them.

Take the subword of all internal letters on $D$. Its product
from $x$ is in the ideal by diamond closure. Inserting each
of the omitted letters individually gives an external edge
here. For $D$ this follows by the same run computation as in
Lemma~\ref{lem:one}, and on $T$ it follows by disjointness.
These insertions are an antichain. Within $D$ and within $T$
this is as before. Across the two groups the transpositions
are disjoint, so the nesting rule for external edges applies.
Any two insertions from $D$ have the forward square, since
$T$ is nonempty. Any two from $T$ have their prescribed
square if the combined insertion is proper. If there are just
two external letters and both are in $T$, their completion
must also have the prescribed order, since removing the
disjoint internal word would otherwise give a different
available square at $x$. Disjoint pairs across the two groups
have only the commuting completion. Thus the hypercube axiom
and Lemma~\ref{lem:word} force the full product to be in
the interval, a contradiction. This proves the degree bound.

\Needspace{5\baselineskip}
\subsection{Comparing the degrees}

Again assume only $\mathcal A$-zeros are present, and compare
a regular path with any other path by induction on $d(x,v)$.
Remove shortcuts. A path still using $L$ has just two steps,
since the sections to and from such a dot admit shortcuts. The
first rectangle is below $B$ in value and the second after
$P$ in position, with no $\mathcal B$-zeros in the full
rectangle.

For two paths of two steps use shortcuts when their middle
dots are comparable. Otherwise use Lemma~\ref{lem:tiny}(1).
Indeed on the relative $1324$ any $\mathcal A$-zero lies
before the earlier middle position and at or above the higher
middle value. Thus only $(1,3)$ can have zero slack.
Only the upper branch could have degree two, and it cannot
have its middle dot in $L$ since then the lower branch
would also have its middle dot in $L$. So the degree bound
rules out this exception.

If at least one path is longer, its first interior position
is at most $P$ and its last interior value exceeds $B$,
by~\eqref{eq:blockers}. Choose the earlier of the two first
interior positions and the larger of the two last interior
values. If the chosen first step is internal, use the
first-dot operation in the proof of Theorem~\ref{thm:grade}.
As in that argument the new rectangle has
unchanged slack, and shortening the chosen path is possible
since the added part of the step sees no $\mathcal B$-zero
and lies below every $\mathcal A$-zero in the original
rectangle. The number of inputs is unchanged. A regular
path stays regular and the transported dots stay admissible,
since new zeros have position before the new start and
$\mathcal B$ is unchanged. Induction gives equality.
For an internal chosen last step use the dual operation.
If both choices are external, both must be on regular
paths, since a two-step path through $L$ cannot supply
either choice. They cannot both be on the same path by
the degree bound. Thus both paths have degree one.
This proves Theorem~\ref{thm:isolatedpaths}. \qed

\Needspace{5\baselineskip}
\subsection{The case of a single sink}

\begin{corollary}\label{cor:rect}
In the setting of this section, if $x_n=n$, dilation and
reconstruction preserve the rank at $(P,B)$.
\end{corollary}
\begin{proof}
For every $i\in U$ there is a regular path to the last dot.
The only case to check up to inversion is where the rectangle
of $i,n$ has only $\mathcal A$-zeros. If $(p,b)$ is such a
zero, the number of $x$-dots after $p$ with value in $(B,b]$
equals
\[
 \#\{r>p:B<v_r\le b\}+\#\{r\le p:x_r\le B\}.
\]
Indeed the upper counts agree at $b$ and $v$ has no low dot
through $p$. This is positive. The greedy construction for
\eqref{eq:goodA}, now allowing positions through $n$ and
values above $B$, supplies a path through $K$ and $V$.
The dots chosen are retained as in Theorem~\ref{thm:isolatedpaths}.
Inversion fixes the last dot.

Every dot of $V$ other than the last has an edge to the last
dot since this step rectangle sees no zero. Hence every dot
of $G$ can reach the last dot. For a fixed such dot, precede
any two paths to the last dot by the same path from an input.
Theorem~\ref{thm:isolatedpaths} gives equality of degrees.
Assigning each dot the negative of its degree to the last
dot now gives the potentials of Lemma~\ref{lem:middle}.
\end{proof}

For the rest of the argument on rank bounds assume $\rho=0$.
Thus $|U|=|V|=m$, the block has length two, and the
component consists of the single cut $(P,B)$. In this case
we will only need numbers on $U$ and $V$, since we can check
the entries after elimination one at a time using either the
matrix or its inverse.
\Needspace{8\baselineskip}
\section{Comparing degrees for different endpoints}\label{sec:bands}

We now establish the rank assertion in the square case of
Section~\ref{sec:frozen}, with $\rho=0$, $P+B=n$ and $m\ge2$. Think of $U$ as row names
and $V$ as column names in a table of path degrees, independently
of the indexing of the flag matrix. Let the four indices below be ranks
from $1$ to $m$ in the indicated orders.
\[
 \begin{array}{c|cc}
 &\text{increasing order}&\text{decreasing order}\\ \hline
 i\in U & a_i\text{ by position}& b_i\text{ by value}\\
 j\in V & f_j\text{ by value}& e_j\text{ by position}.
 \end{array}
\]
Here $f_j$ has one index, distinct from the two-variable slack
$f(p,b)$. Write $D_{ij}$ for the degree in
Theorem~\ref{thm:isolatedpaths} when there is a regular path.
An input edge $i\to u$ means $a_i<a_u$ and $b_i>b_u$.
An output edge $j\to t$ means $f_j<f_t$ and $e_j>e_t$.
All such edges are available. Write $c(i,j)$ for the color
of an edge, zero for internal and one for external.
A path is \emph{pure} if all its interior dots are in $K$, or
all are in $L$. A direct edge is pure.

\Needspace{5\baselineskip}
\subsection{Existence and extension}

If $i,j$ have an $\mathcal A$-zero in their rectangle and
$a_i\ge f_j-1$, there is a pure path through $K$. Indeed, for
such a zero $(p,b)$ let $a$ be the number of inputs through $p$,
$c$ the number of outputs of value at most $b$, and $k$ the
number of $K$-dots in $(p,P]\times(B,b]$. Then
\begin{equation}\label{eq:count}
 k+c-a=\#\{r:p<r\le P,\ v^+_r\le b\}\ge1
\end{equation}
by equality at the cut and the occurrence of $B+1$ at $P$
in $v^+$. Since $a\ge a_i$ and $c<f_j$, we have $k\ge1$.
Use the greedy construction for~\eqref{eq:goodA} with the
position limit $P$ and value limit $B$, which is valid here
since no step of this path can meet a $\mathcal B$-zero.
Dually, if there is a $\mathcal B$-zero and $b_i\le e_j+1$,
there is a pure path through $L$. Inversion on the permutations
interchanges the two statements, sending the four indices
$(a,b,e,f)$ to $(m+1-b,m+1-a,m+1-f,m+1-e)$.

Write $R_i$ for the closed interval with endpoints $a_i,b_i$
and $S_j$ for the closed interval with endpoints $e_j,f_j$.
Call a pair close if $\operatorname{dist}(R_i,S_j)\le1$.
\emph{Every close pair has a regular path.}
Only the case with just one group of zeros needs checking, by
Theorem~\ref{thm:grade}. Suppose this group is $\mathcal A$.
Use the same greedy algorithm with the dots of $U,K,V$ strictly
between the endpoints in both orders, allowing the steps all
the way to $j$. If it fails there must be a zero $(p,b)$ with
no such dot in $(p,j]\times(x_i,b]$. Then $k=0$ in
\eqref{eq:count}. All inputs higher than $x_i$ are through
$p$ and all outputs of value at most $b$ occur after $j$.
Thus
\[
 \max(a_i,b_i)\le a<c\le\min(e_j,f_j)-1,
\]
contrary to closeness. This proves the assertion, including
its inverse version.

If $i\to u$ is an input edge and $D_{uj}$ is defined, then
\begin{equation}\label{eq:extend}
 D_{ij}=c(i,u)+D_{uj}.
\end{equation}
Indeed prepend the input step to a regular path, using a direct
edge if the smaller rectangle contains no zeros. This is still
regular, since zeros of the subrectangle persist. Extending by
an output edge gives the corresponding rule. We use these
rules also when two paths extend to a common starting or ending
dot.

\Needspace{5\baselineskip}
\subsection{A test on four direct edges}

\begin{lemma}\label{lem:four}
Suppose all four edges from inputs $i,u$ to outputs $j,t$ are
available. If the two input dots or the two output dots are
comparable, the two diagonal sums of colors agree. If both
pairs are decreasing, with $i<u$ and $j<t$, the sums agree
provided
\begin{equation}\label{eq:fourtest}
                       a_i<f_j,\qquad b_u>e_t.
\end{equation}
\end{lemma}
\begin{proof}
The comparable case is the triangle rule. With decreasing inputs
and decreasing outputs the relative permutation is $2143$.
The four cross edges force every projected bound to be maximal
except possibly the central one, where the projected slack is
one or two. In other words the relative upper bound is $4231$
or $4321$. Name the four endpoints in order by
\[
 A=4123,\quad B'=2341,\quad C=3142,\quad D=2413,
\]
corresponding to $(i,j),(u,t),(i,t),(u,j)$ respectively.
The only possibility for unequal sums is that exactly $A,B'$ are
external and their simultaneous product is available.
Indeed the following common upper neighbors are always available,
and each has an edge to $4231$.
\[
 \begin{array}{c|cccc}
 \text{pair}&A,C&A,D&B',C&B',D\\ \hline
 \text{successor}&4132&4213&3241&2431
 \end{array}
\]
With just one external edge, the three internal ones force two
entries of the table sharing a common predecessor. They force
$4231$ by diamond closure, which is impossible.
For disjoint external swaps the simultaneous product is required,
so the central slack must be two. If only $C,D$ are external, the
internal pair forces $4321$. With at least three external edges
including $A,B'$ there is no cube since the pair already has top
$4321$ on these positions. The remaining three-edge cases have
a single internal endpoint $4123$ or $2341$. At that vertex the
two short steps on the increasing triple are external, by the
corresponding two entries of the table, and both three-cycles
are available. This contradicts uniqueness. The optional

Suppose therefore that $(i,j),(u,t)$ are external and let $Y$
be the product of these two disjoint swaps from $x$. We show
that $Y$ admits a full completion $w\le v^+$ on the positions
outside these four dots, increasing only the free permutation
as in Lemma~\ref{lem:completion}. For a cut $p\le P$, $b>B$,
the analogue of~\eqref{eq:quota} is automatic unless both
fixed high values are at positions after $p$ and at most $b$.
In that case $p<i$ and $b\ge x_j$. The right side of
\eqref{eq:quota} is at least $k+c-a$ in the notation of
\eqref{eq:count}, now by $x\le v^+$. Here $c\ge f_j$ and
$a<a_i$, so it is at least two by~\eqref{eq:fourtest}.
The inverse calculation uses $b_u>e_t$ in exactly the same
way. All other cut bounds are immediate as in
Lemma~\ref{lem:completion}.

In fact two such disjoint external swaps with a full completion
are impossible. With the completion fixed, increase the free
permutation as long as possible by internal edges staying
below its completed free order. At every stage both specified
swaps are available individually, since their products with
the free changes are at most $w$ and still lack full rank.
They remain external by domination and therefore also have
their simultaneous product below $v$ by the square axiom.
In particular the free permutation cannot reach its completion.
At the last stage every free edge toward that completion is
external. As in the proof of Theorem~\ref{thm:isolatedpaths},
embed the slice for the free interval by restoring the other
four dots, before their swaps. All its points belong to the
ambient slice since even the completed free order with those
dots unswapped is below $v$. Its open cell gives an external
antichain realizing the free completion. Adjoin the specified
two edges to this antichain. Disjoint external edges cannot
be nested, so Lemma~\ref{lem:word} forces $w$ to lie below
$v$, a contradiction.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Extending from a band of the table}

\begin{lemma}\label{lem:band}
Suppose there are numbers $g_i$ on $U\cup V$ satisfying
$D_{ij}=g_j-g_i$ for $|b_i-e_j|\le1$. They satisfy the
same equations on all close pairs. Also $c(i,u)=g_u-g_i$
for every input edge, and likewise for output edges. The
same conclusion holds starting with the band $|a_i-f_j|\le1$.
\end{lemma}

\begin{proof}
We first prove the equations whenever $e_j$ is at distance at
most one from $R_i$. For a fixed input compare the two degrees
at columns $e=r,r+1$ for $r\in R_i$ an integer, or when
$r+1\in R_i$. Both are defined. We claim their difference
is given by the band. If $b_i=r$ or $r+1$ this is known.
If $b_i<r$, then $a_i\ge r$. Compare with the row $u$ having
$b_u=r$. If $a_u<a_i$ use $u\to i$ and
\eqref{eq:extend}. Otherwise some row with $b>r$ precedes
$i$ in position. Indeed at least $r-1$ rows precede it,
and of the $r$ rows with $b\le r$ both $i$ and $u$ are
missing there. This row is a common predecessor and extending
to it proves the same difference. If $b_i>r+1$, then
$a_i\le r+1$. Use the row $u$ with $b_u=r+1$. Either there
is an edge $i\to u$ or a common successor with $b<r+1$ and
$a>a_i$, chosen with $a>r$. Indeed in the absence of $i\to u$,
$a_u<a_i\le r+1$, so among the $m-r$ rows of $a$-index
above $r$ at least one has $b\le r$, since $u$ is missing
and $b_u=r+1$. That row is after $i$, even if $a_i=r+1$,
as $b_i>r+1$. Its rank interval contains $r$, so its two degrees are also
defined, and extension again proves the claim. Summing these
differences from $e=b_i$ gives the desired equations.

Two input dots joined by an edge have intersecting rank
intervals because their two indices run in opposite directions.
Take $e$ in the intersection and apply~\eqref{eq:extend}.
This proves the assertion on input edges. The operation
$w\mapsto w_0w^{-1}w_0$ reverses the paths and exchanges
the input and output indices, sending $(a,b,e,f)$ to
$(m+1-f,m+1-e,m+1-b,m+1-a)$. Hence the result on output
edges follows too.

Finally let $r\in S_j$ be an integer at distance at most one
from $R_i$. Compare $j$ with the column having $e=r$.
We record explicitly the connectivity used in this comparison.
For an input with interval containing $r$, it and the input
of $b$-index $r$ are equal, joined by an edge, or have a
common predecessor or successor whose interval contains $r$.
Indeed if $b_i<r\le a_i$ use the same count as above with
$b_u=r$. If $a_i\le r<b_i$ use its reverse. The claim for
output columns follows by the same reversal of paths.
All columns in this comparison are close to $i$, and their
connecting edge colors are differences of the $g$'s. Extension
therefore transfers the equation at $e=r$ to $j$.
This proves the lemma. The other starting band follows by
inversion.
\end{proof}

\Needspace{5\baselineskip}
\subsection{The transport needed for the band}

Call an internal edge joining an input to a retained $K$-dot
or a retained $K$-dot to an output an $\mathcal A$ swap.
Define $\mathcal B$ swaps using $L$. These designations refer
to the location of the intermediate dot. They do not require
a zero of the indicated kind.

\begin{lemma}\label{lem:bandtransport}
After an $\mathcal A$ swap, identify inputs by value and outputs
by position. The degrees on $|b_i-e_j|\le1$ are unchanged.
More generally, if the original pair had no $\mathcal B$-zero,
every regular path for the new pair avoiding $L$ can be
transported to one of the same degree for the old pair.
\end{lemma}

\begin{proof}
By reverse transpose it suffices to treat an internal $(i,k)$
from $U$ to a retained dot of $K$. Put $y=x(i,k)$ and use the
inherited decomposition $[y,z]$ of $[y,v]$. The input formerly
at $i$ is now at $k$. New zeros occur only before $k$ in
position, and old zeros persist. In particular the $\mathcal B$-zeros
seen by each pair are unchanged. The input indices $b$ and output
indices $e$ are unchanged. All steps disjoint from the exchanged
positions transport back with unchanged colors by commuting
diamonds, since the old rank slack is weakly greater and the
swap is internal. Unmoved dots retained at $y$ are retained at $x$.

Here is the basic comparison for a step $k\to w$ at $y$. If
$x_w>x_k$, use $i\to k\to w$ at $x$. The second step is available
since its rectangle is contained in the new one, and it has the
color of the new step by the forward diamond. If $x_w<x_k$, use
$i\to w$ at $x$. Its rectangle through position $k-1$ is
contained in the rectangle of $(i,k)$, and the rest is the
rectangle of $(k,w)$ at $y$, where the slack is unchanged.
Thus the edge exists and its color is the same by the
common-tail diamond.

If the pair sees a $\mathcal B$-zero and lies in the indicated
band, take a pure path through $L$ at $y$, using the inverse
version of~\eqref{eq:count}. The basic comparison for a path
starting at $k$, or disjointness otherwise, gives a pure path
through $L$ at $x$. Both paths are regular. If the pair has no
$\mathcal B$-zero, a regular path avoiding $L$ always exists at
$y$ for a band pair, by closeness (take the direct edge when
available). We now show how to transport any such path even
without the band condition. Let its final output be $j$.

\emph{Paths meeting position $i$.}
This is a $K$-dot in $y$. Let $u$ be its predecessor and $l$
the first subsequent dot of position greater than $k$, which
exists since $j>P$. Use $u\to k\to l$ at $x$. The first step
has the same high target value as $u\to i$ at $y$, with
no $\mathcal B$ restriction through $k$, and the $\mathcal A$
threshold is sufficient by the old edge $(i,k)$ and the step
at $y$. More explicitly, a zero for $(u,k)$ before $i$ would
block $u\to i$ at $y$ and one from $i$ onwards would have
second coordinate above $B$ and block $(i,k)$ at $x$.
For the second step, any $\mathcal A$-zero with first
coordinate at least $k$ must allow the value at $l$ by
retention of the dot just before $l$ and the step to $l$.
There is no $\mathcal B$ restriction at these high values.
The color of $u\to k$ at $x$ is that of $u\to i$ at $y$.
For $x_u>x_i$ this is a common-head diamond. For $x_u<x_i$
use the triangle rule on $u,i,k$ and the diamond on the
two short edges.

If $l$ immediately follows $i$ on the path at $y$, the
diamond on $(i,k),(k,l)$ at $x$ gives the desired remaining
color. Otherwise let $w_1,\ldots,w_r$ be the intervening dots,
all before $k$ with values above $x_k$. The route
$i,w_1,\ldots,w_r,l$ is also available at $x$, with the same
colors as at $y$, by the common-tail diamond on its first
step and disjointness on the others. Append the same remaining
suffix to $j$ to both this route and $i,k,l$. For this auxiliary
pair $i,j$ at $x$, if there is an $\mathcal A$-zero or there
are no zeros, Theorem~\ref{thm:isolatedpaths} compares the two
degrees. If it has only $\mathcal B$-zeros, shortcut from
$w_1$ to $l$ since all these values are above $B$. On
$i,w_1,k,l$ there is a $1324$ with a possible zero only at
the relative cut $(3,1)$. The lower route starts with the
internal step $(i,k)$, so Lemma~\ref{lem:tiny}(1) gives equality
again. As $i\to k$ is internal, this verifies the replacement.

\emph{Paths meeting position $k$.}
No path can meet both $i$ and $k$ at $y$. A path starting at
$k$ is covered by the basic comparison. Otherwise write
$r\to k\to w$ for the two steps at that dot. Here $r\in U$
and $x_r<x_i$. If $r<i$, transport $r\to k$ back to $r\to i$
by the forward diamond and continue by the basic comparison.
If $i<r<k$, the step $r\to k$ has the color of $(r,k)$ at
$x$, by the common-head diamond. The latter edge exists since
its high range is allowed by $(i,k)$ and $k\le P$. For
$x_w>x_k$ keep $r,k,w$ at $x$, using the forward diamond.

For $x_w<x_k$ the pattern at $x$ on $i,r,k,w$ is $2143$ and
all four cross edges exist. The basic comparison gives $(i,w)$.
For $(r,w)$ the $\mathcal A$ range is contained in that for
$(i,w)$, and any $\mathcal B$ obstruction is excluded by the
hypothesis on the original pair. In this pattern the two sums
must agree since $(i,k)$ is internal, by the local four-dot
calculation at the beginning of Lemma~\ref{lem:four} (which uses
no information about the cut). Consequently
\[
 c(r,w)=c(r,k)+c(i,w),
\]
which is the degree of the two steps at $y$. Replace them by
$r\to w$ at $x$. In every case the resulting path uses only
retained dots, including $k$ when it is used at $x$, and
avoids $L$. This proves the lemma.
\end{proof}

\Needspace{5\baselineskip}
\subsection{The table of degrees}

\begin{theorem}\label{thm:table}
There are numbers $g$ on $U\cup V$ realizing the edge colors
within $U$ and within $V$ by differences. They satisfy
$D_{ij}=g_j-g_i$ for every close pair, for all defined
degrees at pairs seeing at most one kind of zero, and for
every pair seeing both kinds with both a pure path through
$K$ and a pure path through $L$.
\end{theorem}

\begin{proof}
Induct on $d(x,v)$. A band $|b_i-e_j|\le1$ determines the
potentials uniquely up to a common constant if they exist.
Indeed the row and column of the same index are joined, and
so are those of adjacent indices. The necessary and sufficient
checks are equality of the two diagonal sums on each square
with rows and columns of indices $r,r+1$. One can assign the
potentials successively by these squares. The other band
$|a_i-f_j|\le1$ works in exactly the same way.

If there is an $\mathcal A$ swap, induction after this swap
and Lemma~\ref{lem:bandtransport} give the first band, and
then Lemma~\ref{lem:band} gives all the close pairs and the
two sets of edge colors. An $\mathcal B$ swap works with
the other band. In particular the potentials induced by
\emph{any} of these swaps agree, up to translation, since
they agree on a full band. Here the identifications are by
input values and output positions for $\mathcal A$ swaps
and by input positions and output values for $\mathcal B$
swaps.

Suppose there is no swap of either kind. No regular pure
path of two or more steps is possible, since at least one end step
would be internal by Theorem~\ref{thm:isolatedpaths}. Hence
an $\mathcal A$-zero in a pair requires $a_i\le f_j-2$,
and a $\mathcal B$-zero requires $b_i\ge e_j+2$, by
\eqref{eq:count} and its inverse version.

Fix adjacent band indices $r,r+1$. Name the inputs $i,u$
by $b_i=r,b_u=r+1$, and the outputs $j,t$ by
$e_j=r+1,e_t=r$. All four degrees are defined and there is
no $\mathcal B$-zero for them. If either pair of dots is
comparable the diagonal sums agree by~\eqref{eq:extend}.
Otherwise $i<u$ and $x_j>x_t$.
Replace $i$ by the input $i'$ of largest position among
those with $b\le r$. We have $a_{i'}\ge r$, so both cells
in its row at $j,t$ are close. If changed, the original
row has an edge to the new one. Thus the replacement changes
both entries by the same amount. If $a_{i'}>a_u$ then
$u\to i'$ gives equality of sums. If $r<a_{i'}<a_u$,
at least $r$ inputs precede $i'$, with at most $r-1$ inputs
of $b$-index through $r+1$ there. Thus an input of $b$-index
greater than $r+1$ precedes $i'$. Use this common
predecessor and~\eqref{eq:extend}. We may therefore take
$a_{i'}=r<a_u$.

Replace $j$ by the output $j'$ of least value among those
with $e\ge r+1$. We have $f_{j'}\le r+1$. Its two entries
are direct since $a\ge r$ and $b\le r+1$ in both rows.
If changed, there is an edge $j'\to j$. If $f_{j'}<f_t$,
use $j'\to t$. If $f_t<f_{j'}<r+1$, the $m-f_{j'}\ge m-r$ higher outputs
include a common successor of $e$-index below $r$, since
$t,j'$ both have $e\ge r$. This again gives equality. The only remaining
case has $f_{j'}=r+1>f_t$. All four cells are now direct
and~\eqref{eq:fourtest} holds, so Lemma~\ref{lem:four}
finishes the square check. We obtain the first band and
again apply Lemma~\ref{lem:band}.

We next prove the predicted degrees for regular pure paths
through $K$ when there is an $\mathcal A$-zero and either
there is no $\mathcal B$-zero or there is a pure path
through $L$ as well. Remove shortcuts. One of the end steps
is internal. Assume by reversal that it is the first step
$i\to k$. Make this $\mathcal A$ swap. If the path had
at least three steps the shortened path starting at $k$
is available and has the same degree by the forward diamond.
Indeed its next dot is in $K$, and the added value range
below $x_k$ sees no $\mathcal A$-zero since $k$ was
retained. Subsequent positions are after $k$, so the
remaining $K$-dots are still retained. A pure path through
$L$, if needed, is unchanged apart from starting at $k$,
by the common-tail diamond and the unchanged $\mathcal B$
thresholds. Thus induction applies, using either the shortened
path or a shortcut if there are no zeros. For a path of two
steps the new pair sees no $\mathcal A$-zeros. If it sees
no zeros at all, the new direct edge has the old path degree
by the forward diamond. If it sees a $\mathcal B$-zero use
the surviving pure path through $L$, whose degree was the
same at $x$. The agreement on a band after the swap proves
the prediction in all cases. Inversion proves the analogous
assertion through $L$.

It remains to prove the prediction on direct edges. If it
holds there, it also holds for any regular path at a pair
with just one kind of zero. For example with only
$\mathcal A$-zeros, the part from the last input to the
first output goes only through $K$ or is direct. This part
has the predicted degree by the preceding argument or by
shortcutting if its own rectangle has no zeros. The other
steps are within $U$ or $V$.

Suppose a direct edge has the wrong degree. By closeness
and inversion we may take
\begin{equation}\label{eq:far}
                  \max(a_i,b_i)\le\min(e_j,f_j)-2.
\end{equation}
There can be no $\mathcal B$ swap. Otherwise apply it and
identify the two tables by $a,f$, which are unchanged. The
new pair still sees no $\mathcal A$-zero and has a regular
path. Indeed the only possible failure of existence with
only $\mathcal B$-zeros would require
$\min(a,b)\ge\max(e,f)+2$. Transport back by the inverse
version of Lemma~\ref{lem:bandtransport}. The degree comes
from the inductive potentials, which agree by the band,
a contradiction.

Thus whenever $b_i\le e_j+1$, the pair has no
$\mathcal B$-zero, by the pure path existence criterion.
Among pairs with $b_i<e_j-1$ having a defined but incorrect
degree choose one minimizing $e_j-b_i$. Set $b=b_i$, $e=e_j$.
Take a regular path. By the preceding pure path argument, the
segment from its last input $i_0$ to its first output $j_0$
must shortcut to a direct edge with incorrect degree. In
particular
\[
 b_{i_0}\le b,\quad e_{j_0}\ge e,\quad
 a_{i_0}< f_{j_0},
\]
where the last inequality follows from noncloseness and the
first two.

Let $u$ be the input of $b$-index $e$, and $t$ the output
of $e$-index $e-1$. If $u<i_0$ then $u\to i_0$, so
using the path through $i_0,j_0$ to $j$ gives an incorrect
degree for $u,j$, in the band. Similarly if $x_t>x_{j_0}$,
extension from $i$ through $i_0,j_0$ to $t$ gives an incorrect
degree with a smaller gap, or one in the band. This uses the
already established edge colors within the input and output
sets. We have $i_0<u$ and $x_{j_0}>x_t$.

All four cells on $i_0,u$ and $j_0,t$ are direct. There is no
$\mathcal B$-zero by the index inequalities, and the
$\mathcal A$ thresholds permit them all because $i_0,j_0$
is direct. Their diagonal sums agree by
Lemma~\ref{lem:four}, since $a_{i_0}< f_{j_0}$ and
$b_u=e>e_t$. But $u,t$ is in the band, $u,j_0$ has the
predicted color by extension to $u,j$, and $i_0,t$ has it
by extension to $i,t$ and minimality of the gap. This
contradicts the choice of $i_0,j_0$ and finishes the induction.
\end{proof}

\begin{theorem}\label{thm:isolated}
Dilation and reconstruction preserve the rank at every isolated
component of $\Omega$.
\end{theorem}
\begin{proof}
For $m=1$ the rank is preserved by Theorem~\ref{thm:zeros}
and the pivot minor. Assume $m\ge2$ and take the potentials
of Theorem~\ref{thm:table}. Let $F$ be the matrix with entries
$F_{ij}(K)$ in row $j\in V$, column $i\in U$. Define $F'$
similarly for the inverse flag matrix, using $L$ as pivots.
In dot indices that matrix is $N^{-1}$ up to simultaneous
reordering. Its edge coordinates have the prescribed scaling
by the triangle rule. The zero equations still hold for the inverse. In fact for
any invertible representative one has
\[
 r_{M^{-1}}(b,p)=b-p+r_M(p,b).
\]
Both $p-r_M(p,b)$ and $b-r_{M^{-1}}(b,p)$ measure the dimension of
the intersection of the first $p$-space of the flag with the
standard $b$-space. The same identity holds for permutation
matrices, so no invariance of positive-slack equations is assumed
in applying the zero-cut formulas to the inverse.

For a direct edge the entry of $F$ scales by $s^{g_j-g_i}$,
by shortcuts in its rectangle. When there is an
$\mathcal A$-zero, first eliminate $K_-$ as in
Lemma~\ref{lem:middle}. The entry at the pair is now zero.
In the further expansion through retained $K$-dots, all steps
start or end in $K$, hence cannot see a $\mathcal B$-zero.
Each step therefore gives either zero or an edge variable.
The resulting products are on pure paths through $K$. If
no such path exists, the entry is zero both times. If there
is such a path and either no $\mathcal B$-zero or also a pure
path through $L$, its scaling is as required by
Theorem~\ref{thm:table}. Dually the corresponding conclusions
for $F'$ hold on interchanging the two kinds of zeros and
interchanging $K,L$. The degrees for the two matrices agree
in these uses of the theorem, since inversion preserves the
edge colors. Thus for each pair at least one of $F,F'$ has
its required scaling.

In the order $U,K,L,V$ the matrix $N$ is block lower
triangular with both blocks joining $K,L$ zero. Direct block
inversion gives
\[
                   F'=-N_{V,V}^{-1} F N_{U,U}^{-1}.
\]
The two diagonal blocks already scale by the prescribed
potential differences throughout. Both are unit triangular
in position order. In the last identity the entry at $j,i$
of $F'$ is therefore the negative of the corresponding entry
of $F$ plus terms involving entries of $F$ on strictly shorter
position intervals. Induction on $j-i$ gives the required
scaling on both sides for every pair. Thus $F$ changes by
invertible diagonal row and column factors. The cut rank is
$|K|+\rk F$, proving the theorem.
\end{proof}
\Needspace{8\baselineskip}
\section{External dilation and the hypercube recurrence}\label{sec:conclusion}

\begin{theorem}\label{thm:dilation}
For every hypercube decomposition $[x,z]$ of $[x,v]$ in $S_n$,
the dilation $\delta_s(X_C,X_H)=(X_C,sX_H)$ satisfies
\[
 \delta_s\bigl(\iota(S_{x,v})\bigr)=\iota(S_{x,v})
 \qquad(s\in\Gm).
\]
\end{theorem}
\begin{proof}
Suppose otherwise, and choose a failure of smallest $n$ and
then smallest $d(x,v)$. By Theorem~\ref{thm:square} there is
a failing cut. By Proposition~\ref{prop:endpoints}, after
applying $w\mapsto w_0w^{-1}w_0$ if necessary, there are
multiple sources. This operation interchanges source and
sink roles by reversal of the matrix transpose and preserves
the dilation condition. By Proposition~\ref{prop:skew}
an entire component fails. Its block has the form
$(B,H_0,H_0-1,\ldots,B+1)$ of Section~\ref{sec:frozen}, with $B$ at
position $P$. In particular $(P,B)$ fails and $r_v(P,B)=P-1$.
Every source is an input at this cut by Theorem~\ref{thm:square},
so $m\ge2$.

If there are at least two sinks, Proposition~\ref{prop:skew}
makes the block a pair. The component is isolated, and
Theorem~\ref{thm:isolated} gives rank preservation at $(P,B)$.
If there is just one sink, it must be both the last position
and the position of the value $n$. Thus $x_n=n$, and
Corollary~\ref{cor:rect} gives the same rank preservation.

At the generic point of the slice, let $A(s)$ be the submatrix
of $M(s)$ at this cut. Since $\rk A(s)=P-1$ for every $s\in\Gm$,
its minors of order $P$ vanish identically. Differentiating at
$s=1$ gives
$A'(1)\ker A(1)\subseteq\operatorname{im}A(1)$.
Indeed, in constant bases in which $A(1)$ has an identity
block of size $P-1$ and zeros elsewhere, these derivatives
include every entry of the complementary block of $A'(1)$.
This contradicts failure in~\eqref{eq:obstruction}.
\end{proof}

\begin{corollary}[Theorem~\ref{thm:main}]
Identity~\eqref{eq:target} holds for every hypercube decomposition in type~$A$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:dilation}, Corollary~\ref{cor:signs}
and Theorem~\ref{thm:action}.
\end{proof}
\clearpage
\appendix
\Needspace{8\baselineskip}
\section{An exact check through eight letters}\label{sec:finite}

\begin{theorem}\label{thm:eight}
For $n\leq 8$, every hypercube decomposition in $S_n$ satisfies
$\mathcal D(x,z,v)$ and hence \eqref{eq:target}.
\end{theorem}

\begin{proof}
We describe a finite verification using only integer operations.

First reduce by Proposition~\ref{prop:raise}. Since each use raises the
length of the bottom by one, it suffices to consider the pairs $(x,v)$
for which both the left and the right descent sets of $v$ are contained
in those of $x$, on the corresponding sides. For $z=x$ we can use
Theorem~\ref{thm:external}, and for $z=v$ the action is trivial.
If $|E|=d$, the whole space is the slice. There is also nothing to
check when there are integers $b_i$ on the dots with
\[
 b_j-b_i=\mathbf 1_{\{(i,j)\in H\}}\qquad ((i,j)\in E).
\]
In this case $t_{x_i}=s^{b_i}$ gives precisely the desired dilation.

The enumerator uses the following rules.
\begin{enumerate}
\item Generate all permutations and their ordinary and inverse descents,
inversion lengths, rank matrices and transposition edges. Test all the
pairs just specified, using the rank criterion. For speed, groups of
sixteen ranks are stored in the sixteen four-bit fields of a
64-bit unsigned integer. Every relevant rank is between zero and seven,
so adding eight in each field before subtracting prevents borrowing,
and the high bits of the fields give the simultaneous comparisons.
\item For a fixed pair visit the interval by following covers down from
$v$, stopping before leaving the upper ideal of $x$. Group the elements
$z$ by the set of atoms of $[x,v]$ below $z$, retaining one of greatest
length per group. This retains every diamond-closed $[x,z]$.
Indeed every $w\le v$ above $x$ all of whose atoms belong to $[x,z]$
must belong to it. Induct on $d(x,w)$. For rank at least two take the
last two steps of a saturated chain and use the second middle element
in that rank-two interval, then apply diamond closure. This also proves
uniqueness of the greatest element of the group in the case at issue.
There are at most sixteen atoms since the graph of cover swaps on
the dots is triangle-free, so Mantel's bound applies.
\item Test the potential equations above by merging components and
translating all potentials in one component to satisfy each new edge.
For the remaining triples check the diamond axiom and the cluster
axiom by traversing the internal edges starting at $x$. At each
internal vertex process all antichains in order of their subset masks.
A new top must be an upward neighbor of every one-deletion vertex.
For pairs it must be unique by hypothesis. For larger sets uniqueness
as an undirected common neighbor was proved in
Lemma~\ref{lem:word}. Check distinctness of the vertices in each cube.
For more than eighteen outgoing external edges the code only applies
the necessary pair tests. This shortcut can retain extra cases and
cannot discard a hypercube decomposition.
\end{enumerate}

The independent polynomial check uses all cuts $(p,b)$. Write $I'$ for
the dots with $i\le p$ and $x_i\le b$, $J'$ for those with $j>p$
and $x_j>b$, and $K$ for those with $k\le p$ and $x_k>b$. In the
dot-indexed notation of Lemma~\ref{lem:embed} the residual matrix is
\[
 A=N_{J',I'}-N_{J',K}N_{K,K}^{-1}N_{K,I'}.
\]
The southwest rank is $|K|+\rk A$, by eliminating the invertible
submatrix $N_{K,K}$. Substitute omitted coordinates by choosing the
lexicographically first equality cut in their rectangles, in order of
increasing $j-i$. For every cut take all minors of $A$ of size
$r_v(p,b)-|K|+1$, dropping zeroes and repetitions. These polynomials
cut out the image of $S_{x,v}$ in edge coordinates.

Use degree one on $H$ and zero on $C$. Certify each homogeneous
polynomial immediately. From other polynomials subtract monomial
multiples of certified ones, cancelling a term divisible by a certified
leading monomial with unit coefficient. Use graded lexicographic
order on the sorted lists of factors, with longer lists greater.
Each cancellation replaces a monomial by smaller ones in a
multiplicative well-order. Whenever a remainder is homogeneous,
add it to the certified equations, and repeat until finished.
Every replacement preserves the common zero set, since the
polynomial subtracted is in the ideal of previously certified equations.
No assertion about a Gr\"obner basis is required.

The finite counts are as follows. The two rightmost columns distinguish
whether all equations were already homogeneous or reduction was used.
\[
\begin{array}{crrr}\toprule
 n&\text{retained}&\text{immediate}&\text{after reduction}\\ \midrule
 1\text{--}5&0&0&0\\
 6&55&47&8\\
 7&4{,}288&3{,}376&912\\
 8&292{,}699&220{,}541&72{,}158\\ \midrule
 \text{total}&297{,}042&223{,}964&73{,}078\\ \bottomrule
\end{array}
\]
There were no unresolved polynomials. All the resulting zero sets
are invariant under \eqref{eq:dilation}. Theorem~\ref{thm:action} and
Corollary~\ref{cor:signs} now give the assertion.
\end{proof}

\Needspace{14\baselineskip}
\Needspace{8\baselineskip}
\section{Direct polynomial check through six letters}\label{sec:directcheck}

We evaluated both sides of~\eqref{eq:target} for every proper
decomposition in $S_n$ with $n\le6$, using only the definitions.

The second column counts intervals including singleton intervals.
The third counts all $x\le z<v$ before checking the two axioms.
The last column counts the proper decompositions for which
$P_{x,v}\ne1$.
\[
\begin{array}{crrrr}\toprule
 n & [x,v] & (x,z,v) & \text{proper decompositions}& P_{x,v}\ne1\\ \midrule
 1&1&0&0&0\\
 2&3&1&1&0\\
 3&19&25&22&0\\
 4&213&875&594&19\\
 5&3{,}781&49{,}019&21{,}709&1{,}990\\
 6&98{,}407&4{,}455{,}257&1{,}064{,}775&179{,}384\\ \bottomrule
\end{array}
\]

For fixed $v$ and $z<v$, process the bottoms $x\le z$ by decreasing
length. If any internal outgoing neighbor has failed for the same
$z,v$, then the current ideal contains a vertex where an axiom
fails. Otherwise the tests at $x$ suffice, since every higher member
of $[x,z]$ lies above an internal neighbor of $x$. Check all diamonds
by intersecting the outgoing neighbor sets of pairs of internal
endpoints. For the external condition process antichains by cardinality.
All proper faces are forced by uniqueness on smaller antichains.
Check that the union of the faces obtained by deleting one label has
exactly $2^k-1$ vertices for $k$ labels. The remaining choices for
the top are the common outgoing neighbors of the tops of these faces,
in the interval and outside the union. Require exactly one choice.

For the polynomials start with $R_{a,a}=1$, and take $R_{a,b}=0$
when $a\not\le b$. With a right descent $s$ of $b$ use
\[
 R_{a,b}=\begin{cases}
 R_{as,bs}&as<a,\\
 qR_{as,bs}+(q-1)R_{a,bs}&as>a.
 \end{cases}
\]
For $x<v$ form $\sum_{x<a\le v}R_{x,a}P_{a,v}$ and take the
negative of its part of degree strictly below $d(x,v)/2$ to obtain
$P_{x,v}$. Check the entire defining identity before using these
polynomials. For each accepted triple sum over all subsets of the
external endpoints, using the top for the maximal elements of the
subset. The two coefficient lists in~\eqref{eq:target} agree in
every case.

\Needspace{23\baselineskip}

\end{document}